\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype,needspace}
\DeclareMicrotypeSet[expansion]{papertext}{encoding=T1,family=lmr}
\UseMicrotypeSet[expansion]{papertext}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks, linkcolor={red!50!black}, citecolor={blue!50!black}, urlcolor={blue!75!black},
pdftitle={Exponential Mahler Growth of Laurent Maps},pdfauthor={JiaRui Fei},pdflang={en-US}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.15em#1}}

\allowdisplaybreaks[2]
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\Log}{Log}

\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title{Exponential Mahler Growth of Laurent Maps}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\date{}

\begin{document}
\begin{abstract}
Let $F$ be a birational map over $\Q$ preserving a Krull domain of integral Laurent polynomials that contains the coordinates and has only the units $\pm1$. If the degree of a rational function over $\Q$ grows exponentially under iteration, its logarithmic Mahler measure is comparable to its degree along every subsequence of integral Laurent iterates in any fixed birational chart over $\Q$.

For dominant maps with nonzero constant logarithmic Jacobian, we show that at exponential scales dominating the degree, the normalized Ronkin functions converge if and only if the normalized weight functions converge. Suppose the iterates are Laurent and the first two dynamical degrees satisfy $\lambda_1^2>\lambda_2$. The logarithms of the coordinate moduli have at most two exponential rates above $\sqrt{\lambda_2}$. For a family of surface maps with two such rates the error in Mahler measure decays exponentially. When the smaller rate drops to one, the deficit from the leading term is at least linear. Under the ring hypothesis above, a single function on the torus determines the coefficient of $\lambda_1^n$ for every rational function. On such surfaces the averaged error stays bounded in charts parametrizing the real axes.

For arbitrary dominant rational maps under the same degree gap, we use moving curves to prove that the joint Newton polytopes of reduced coordinates have a common limit shape. The square root of the second projective degree of the iterate gives a sharp bound for the Hausdorff error. Under the ring and Jacobian hypotheses the bound also holds for the numerator and denominator separately.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

Fix integers $a>b\ge3$. The birational map
$F(x,y)=(y,(y^a+y^b)/x)$ has Laurent iterates.
Their projective degrees depend only on $a$, but the
\emph{logarithmic Mahler measure} $m$ of the first coordinate
detects both exponents. If $\lambda+\lambda^{-1}=a$ and
$\rho+\rho^{-1}=b$ with $\lambda>\rho>1$, we prove that
\[ m(x\circ F^n)=c_+\lambda^n-c_-\rho^n+O(\tau^n) , \]
where $c_+,c_->0$ and $0<\tau<1$. At $b=2$ the
degree sequence is unchanged, but the deficit from the
leading term is at least linear in $n$ (Proposition~\ref{prop:tworates}).

At the other extreme, a coordinate can have exponential
degree growth and Mahler measure zero at every time.
Hone \cite{Hone} compared the growth rates of Mahler measure
and degree for maps with the Laurent property.
We ask when the measure detects the degree growth of a
single function and what determines its leading terms.

Let $x=(x_1,\ldots,x_d)$ denote the coordinates on $(\C^\times)^d$
and $F$ a dominant rational self-map. We write $\sigma f=f\circ F$
and $f_n=\sigma^n f$ for $f\in\C(x)^\times$. The degree of a
rational function is the larger of the total degrees of its
coprime numerator and denominator. We compute the projective
degree of a map in the chart $[1:x_1:\cdots:x_d]$, using
a \emph{reduced} tuple of homogeneous coordinates, all of the
same degree and with no common factor. Write
\[ D_n=\deg F^n,\qquad d_n=1+\deg f_n,\qquad \lambda=\lim_n D_n^{1/n},\qquad \lambda_f=\lim_n d_n^{1/n} . \]
The number $\lambda$ is the \emph{first dynamical degree} of $F$.
Lemma~\ref{lem:degrees} proves the existence of $\lambda_f$
and identifies its possible values.

Let $\mu$ be Haar probability on $\T^d$, where $\T$ is the unit
circle. The \emph{Ronkin function} of $f$ is
\[ m_u(f)=\int_{\T^d}\log|f(e^u z)|\,d\mu(z),\qquad u\in\R^d, \]
where $e^u z=(e^{u_i}z_i)_i$. We have $m(f)=m_0(f)$.
For rational functions the integral is the difference of the
integrals for the numerator and denominator. We use Euclidean
norms and write $a\ll b$ if $|a|\le Cb$ for a fixed constant,
and $a\asymp b$ if both $a\ll b$ and $b\ll a$.

\step{A change of variables}
Suppose $F$ is birational over $\Q$ and preserves a Krull
domain $A$ in the sense that
\[ \Z[x]\subseteq A\subseteq\Z[x^{\pm1}],\qquad \sigma A=A . \]
The units of $A$ are signed monomials. Write $\lambda_{\rm u}$ for
the spectral radius of $\sigma$ on
$(A^\times/\{\pm1\})\otimes_\Z\R$, with $\lambda_{\rm u}=0$ if the
only units are signs. The degrees of iterates of a basis of
unit monomials give $\lambda_{\rm u}\le\lambda$.

\begin{maintheorem}\label{thm:chart}
Let $F,A$ be as above, and suppose $f\in\Q(x)^\times$
satisfies $\lambda_f>\max(1,\lambda_{\rm u})$. In any fixed
birational chart $x=Q(y)$ over $\Q$ we have
\[ m(f_n\circ Q)\asymp d_n \]
as $n\to\infty$ through any infinite set of times for which
$f_n\circ Q$ is an integral Laurent polynomial in $y$.
\end{maintheorem}

Theorem~\ref{thm:chart} requires no Jacobian condition.
Consider a Laurent phenomenon algebra over $\Z$ with all
variables mutable. A \emph{two-sided mutation loop} returns to
the initial seed up to permutation and compatible signs and
preserves the mutation pattern in both directions. The
\emph{upper algebra}, the intersection of the Laurent rings of all clusters,
satisfies the ring hypotheses with $\lambda_{\rm u}=0$
by \cite[Corollary~4.3]{Gap}. Every cluster variable is Laurent
in every cluster \cite[Theorem~5.1]{LP}. Thus a cluster variable
with $\lambda_f>1$ has measure comparable to its degree in
every fixed cluster. For general cluster maps even the
exponential rate of the measure can depend on the seed
\cite{Entropy}.

\step{Limits at all radii}
For a nonzero Laurent polynomial $P=\sum_\alpha c_\alpha x^\alpha$ let
$\supp P=\{\alpha:c_\alpha\ne0\}$. Its \emph{Newton polytope}
is the convex hull of $\supp P$. Its \emph{weight function}
$h_P$ is the support function of this polytope, where for
any nonempty compact convex set $K$ we write
$h_K(v)=\max_{a\in K}\langle a,v\rangle$. Define
$h_{P/S}=h_P-h_S$. Multiplicativity of leading forms makes
this independent of the representation. Write
$\Log z=(\log|z_i|)_i$ and $T=T_F=(h_{F_i})_i$.
The \emph{logarithmic Jacobian} is the determinant of
$J_F=(x_j(\partial F_i/\partial x_j)/F_i)_{ij}$.
For a random vector $X$ on $\T^d$ we write
$\|X\|_*=\sup_{p\ge1}\|X\|_{L^p}/p$.
This norm is finite precisely when $\|X\|$ has a finite
exponential moment, as one sees by expanding the exponential.

\begin{maintheorem}\label{thm:transfer}
Let $F$ be dominant over $\C$ with nonzero constant logarithmic
Jacobian. Suppose $b_n>0$, $d_n\ll b_n$ and
$\liminf_n b_n^{1/n}>1$. For any fixed dominant rational
self-map $Q$ over $\C$ write
$Y_n^Q(y)=b_n^{-1}\log|f_n(Q(y))|$.
Along any given subsequence the following are equivalent.
\begin{enumerate}
\item $h_{f_n}/b_n$ converges pointwise on $\R^d$.
\item $m_u(f_n)/b_n$ converges for every $u\in\R^d$.
\item $Y_n^Q(e^u z)$ converges in $L^1(\T^d)$ for every $u\in\R^d$.
\item $Y_n^Q$ converges locally in Lebesgue measure on $(\C^\times)^d$.
\end{enumerate}
When these conditions hold, $Y_n^Q(e^u z)$ converges almost
everywhere for each fixed $u$. Its limit $Y^Q(e^u z)$ satisfies
\[ \sup_{u\in\R^d}\frac{\|Y_n^Q(e^u z)-Y^Q(e^u z)\|_*}{1+\|u\|}\longrightarrow0 . \]
For fixed $F,Q$ the limit $H$ in (1) determines $Y^Q$.
Conversely, if $M(u)$ is the limit in (2), then
$H(v)=\lim_{t\to\infty}M(tv)/t$.

If the $f_n$ are Laurent polynomials along the subsequence, (1)
is equivalent to Hausdorff convergence of their Newton polytopes
divided by $b_n$. It is also equivalent to convergence of
$b_n^{-1}\log\max_{z\in\T^d}|f_n(e^u z)|$ for every $u$. The latter
limit is the essential supremum of $Y^{\rm id}(e^u z)$ in $z$.
\end{maintheorem}

One may take $b_n=d_n$ when $\lambda_f>1$, or use the same
scale $b_n=D_n$ for all functions when $\lambda>1$.
In (2) it matters that we take the means before substitution. Take $F(x)=x^{-a}$
with $a\ge2$ an integer, $f=x$ and $b_n=a^n$. The normalized
weights alternate between $v$ and $-v$. Yet after the birational
change $Q(y)=(y-1)/(y+1)$ the means of $Y_n^Q$ vanish at every
radius, since $Q(-y)=1/Q(y)$.

\step{Projective degree and individual functions}
For $1\le j\le d$ let $\lambda_j$ denote the \emph{$j$th dynamical
degree}, the exponential growth rate of the degrees of the inverse
images under $F^n$ of general linear subspaces of codimension $j$.
Thus $\lambda_1=\lambda$. We set $\lambda_0=1$ and use the convention
$\lambda_2=1$ when $d=1$.

For $d\ge2$ and $\lambda^2>\lambda_2$, Dang and Favre
\cite[Theorem~1]{DF} proved that there is a constant $c_D>0$ such that
\begin{equation}\label{eq:df}
 D_n=c_D\lambda^n+O_\eta(\eta^n)
 \qquad\big(\sqrt{\lambda_2}<\eta<\lambda\big).
\end{equation}
Here we take the hyperplane class on $\PP^d$. Their theorem
applies to any ample class on a normal projective variety in
characteristic zero, without restrictions on the coordinate
functions or the Jacobian. Hu \cite[Theorem~1.5]{Hu} extends
the asymptotic to higher codimension $j$ when
$\lambda_j^2>\lambda_{j-1}\lambda_{j+1}$.

The opening example shows that a second exponential term in
the measure can exceed the error in \eqref{eq:df}. We describe
these terms using the \emph{periodic rays} of $T$. A ray consists
of the positive multiples of a nonzero vector $r$. It has
period $q$ and \emph{rate} $\rho$ if $q$ is the least positive
integer with $T^q r=\rho^q r$ for some $\rho>0$. Inequalities
between vectors are coordinatewise.

\begin{maintheorem}\label{thm:rays}
Suppose all positive iterates of $F$ are Laurent, the logarithmic
Jacobian is a nonzero constant and $\lambda>\sqrt{\lambda_2}$.
There are exactly one or two periodic rays of rate greater
than $\sqrt{\lambda_2}$. We can choose generators $r_i$ and
a permutation $\pi$ of their indices so that
\[ T r_i=\rho_i r_{\pi(i)},\qquad \rho_{\pi(i)}=\rho_i>\sqrt{\lambda_2},\qquad \max_i\rho_i=\lambda . \]
For each $u$ there are nonnegative measurable functions $G_{i,u}$ on $\T^d$,
independent of $f$, with $G_{1,u}G_{2,u}=0$ almost everywhere
when there are two rays. For every $f\in\C(x)^\times$ and every
$\eta>\sqrt{\lambda_2}$,
\begin{equation}\label{eq:expansion}
 \log|f_n(e^u z)|=\sum_i \rho_i^n h_f(r_{\pi^n(i)})G_{i,u}(z)
                     +O_{f,\eta,u,z}(\eta^n).
\end{equation}
For fixed $u,f,\eta$ the bound holds almost everywhere. Its
implied constant has a finite exponential moment, uniformly for
$u$ in compact sets. In particular
\[ m_u(f_n)=\sum_i\rho_i^n h_f(r_{\pi^n(i)})\int G_{i,u}\,d\mu +O_{f,\eta}\big((1+\|u\|)\eta^n\big). \]
A single ray has a nonnegative generator. If the two rates
differ, the faster ray is nonnegative and the slower one is
nonpositive.
\end{maintheorem}

Both possibilities for $\pi$ occur. For $F(x)=2x^{-a}$
with $a\ge2$ an integer, the two rays are interchanged and
$m(F^n)=(1-(-a)^n)\log2/(1+a)$.
For a birational surface map, $\lambda_2=1$, so we may take
any $\eta>1$. Even with only one expanding ray, a bounded
error can fail on the unit torus, as it does for $b=2$
in the opening example. In higher dimensions
Section~\ref{sec:rays} gives a version of the theorem with
a possibly smaller threshold.

\step{Leading coefficients}
Theorem~\ref{thm:group} treats maps with $D_n\asymp\lambda^n$
and $\lambda>1$ without a gap assumption. When the normalized
weight maps have only finitely many subsequential limits, they
converge geometrically on residue classes, as do the normalized
measures. When there are infinitely many limits, even a
convergent normalized measure can have a deficit of at least
$c/n^2$ for infinitely many $n$, with $c>0$ (Section~\ref{sec:slow}).

For a birational map over $\Q$ preserving a Krull domain as
above, Theorem~\ref{thm:one} gives a single expanding ray above
the threshold when the logarithmic Jacobian is a nonzero
constant, $\lambda^2>\lambda_2$ and $\lambda_{\rm u}<\lambda$.
In this case fix a birational chart $Q$. For all functions
with $\lambda_f=\lambda$ whose iterates are Laurent infinitely
often in this chart, the ratio of $m(f_n\circ Q)$ to $\deg f_n$
has the same limit (Corollary~\ref{cor:ratio}). This limit is
positive if one such function has integral Laurent iterates
in the chart infinitely often.

\step{Degree after cancellation}
We compare degrees on moving curves. The comparison also gives a result for
arbitrary dominant rational self-maps of $\PP^d$ with $d\ge2$
and $\lambda^2>\lambda_2$. The \emph{joint Newton polytope},
the convex hull of the supports of a reduced tuple, approaches
a dilate of a common compact convex set with Hausdorff error at most
a constant times the square root of the second projective degree
of $F^n$ (Theorem~\ref{thm:shape}). The order is sharp. In
the single-ray case of Theorem~\ref{thm:one} the bound holds
for the numerator and denominator separately
(Proposition~\ref{prop:separate}).

\step{Averaging on a surface}
For surfaces in the single-ray case of Theorem~\ref{thm:one},
the small values of $p_n$ for a nonconstant polynomial $p$
determine whether the averaged error stays bounded. Indeed,
the error for $\log^+|p_n|$ is uniformly bounded on compact
subsets of the complex torus, where $\log^+t=\max(0,\log t)$
for $t>0$ and $\log^+0=0$. Proposition~\ref{prop:surface}
bounds the full error in $L^1$ in charts parametrizing the
real axes.

On the original unit torus, Propositions~\ref{prop:boundary}
and~\ref{prop:derivatives} give sufficient conditions for bounded
error in terms of the zero set of $G$ and the derivatives before
escape. In dimension four the error can grow linearly
(Section~\ref{sec:product}). On surfaces the question remains
open. For each $\beta>0$, Proposition~\ref{prop:sublevel} gives a
surface map for which $\mu\{G<s\}$ is not
$O((\log(1/s))^{-\beta})$ as $s\downarrow0$.

\Needspace{10\baselineskip}
\section{One function in different coordinates}

\subsection{Degree growth of a rational function}

\begin{lemma}\label{lem:degrees}
For every dominant rational $F$ over $\C$ the limit $\lambda_f$
exists. For nonconstant $f$ it belongs to
$\{\lambda_i/\lambda_{i-1}:1\le i\le d\}$. In particular, for
$d\ge2$ either $\lambda_f=\lambda$ or $\lambda_f\le\lambda_2/\lambda$.
For $1<\theta<\lambda_f$ we have
\[ d_j\ll_{F,f,\theta}\theta^{j-n}d_n\qquad(0\le j\le n). \]
\end{lemma}

\begin{proof}
For constant $f$ the assertion is immediate. Otherwise let
$E=\C(f_i:i\ge0)$. Choose a transcendence basis of $E$ among
the $f_i$ and extend it to one of $\C(x)$ by adjoining
coordinates $z_1,\ldots,z_b$. If $K$ is the field generated
by the first basis over $\C$, then
$[E:K]=[E(z):K(z)]\le[\C(x):K(z)]<\infty$. Thus
$E=\C(f_i:i\in I)$ for some finite $I$ containing zero.

Let $X$ be the closure of the image of $(f_i)_{i\in I}$ in a
product of projective lines. The shift induces a dominant
rational map on $X$. Take its product $G$ with the identity on
the last $b$ factors of $Y=X\times(\PP^1)^b$. The map
$\psi\colon\PP^d\dashrightarrow Y$ given by $((f_i)_{i\in I},z)$
is generically finite. For the Segre hyperplane class $H$ on $Y$,
\[ \deg(G^n\circ\psi)=b+\sum_{i\in I}\deg f_{n+i}\asymp d_n . \]
Indeed products of entries of the reduced homogeneous pairs
have no common factor, and $\deg f_{n+i}\le(\deg f_n)\deg F^i$.

This degree is comparable to $c_n=H^{d-1}\cdot(G^n)^*H$.
On a resolution of the graph of $\psi$, let $L_1,L_2$ be the
two hyperplane pullbacks. Each is bounded above by a fixed
multiple of the other up to an effective divisor, since each
is big. On a further resolution let $N$ be the pullback of $H$
from the image by $G^n\circ\psi$. Intersecting with nef classes
and using the projection formula gives
$L_1^{d-1}N\asymp L_2^{d-1}N=(\deg_{\rm top}\psi)c_n$, where
$\deg_{\rm top}\psi$ is the generic number of preimages.

It follows that $\lambda_f$ exists and is the first dynamical
degree of $G$ \cite[\S1.1]{Xie}. The identity factors leave
the first dynamical degree of the shift unchanged, as is also
clear by expanding the intersection on the product. Dropping
the $z$ coordinates from $\psi$ gives a semiconjugacy from
$F$ to the shift. On smooth models the product formula
of Dinh and Nguy\^en \cite[Theorem~1.1 and Proposition~3.6]{DN}
expresses $\lambda_j$ as the maximum of the products of a
dynamical degree of the shift and a relative dynamical degree
of $F$ over the shift, with indices adding to $j$. Both lists
start at one and are log-concave. Thus this maximum is the
product of the $j$ largest successive ratios in the two lists
combined. In particular the first ratio for the shift occurs
among the ratios for $F$.

For the backward estimate we adapt the birational argument
of \cite[Lemma~2.2]{Entropy}. Among the successive ratios of
the dynamical degrees of $G$, let $\nu$ be the first strictly
below $\lambda_f$, or zero if there is none. Increasing $\theta$
strengthens the assertion, so choose
$\sqrt{\lambda_f\nu}<\theta<\beta<\lambda_f$. At the last
index where the ratio is $\lambda_f$, Xie's inequality
\cite[Theorem~3.7 and Remark~3.8]{Xie} gives, for all sufficiently
large $m$,
\[ c_{k+2m}+(\lambda_f\nu)^m c_k\ge\beta^m c_{k+m}\qquad(k\ge0). \]
Indeed the corresponding combination of the hyperplane pullbacks
at times $0,m,2m$, with coefficient one at $2m$, is big. Pull
back by the dominant shift by $k$ on the orbit graphs and
intersect with the initial hyperplane class to power $d-1$.
Choose $m$ with $c_m\ge\theta^m c_0$ and
$\beta^m-(\lambda_f\nu/\theta)^m\ge\theta^m$.
Induction gives $c_{(l+1)m}\ge\theta^m c_{lm}$. Round $j$ down
and $n$ up to multiples of $m$. The claim follows from
$c_i\asymp d_i$ and $d_{i+r}\le D_r d_i$ for $0\le r<m$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:chart}}

Write $P_n=f_n\circ Q$ and fix $\max(1,\lambda_{\rm u})<\theta<\lambda_f$.

\step{Poles and multiplicities}
For a height-one prime $\mathfrak p$ of $A$ write
$\nu_{\mathfrak p}$ for the corresponding discrete valuation.
Since $A$ is Krull, only finitely many orders of any
$g\in\Q(x)^\times$ are nonzero, and $g\in A$ precisely when
all are nonnegative. Write $\divi_A g=\sum_{\mathfrak p}
\nu_{\mathfrak p}(g)\mathfrak p$. The automorphism $\sigma$
permutes these primes and preserves orders. Inverting all
coordinates gives $\Z[x^{\pm1}]$ and removes precisely the
finitely many \emph{boundary primes}, those dividing some $x_i$.
Primes over a rational prime $p$ are periodic since they
occur in $\divi_A p$.

Over $\Q$ the change of variables identifies two nonempty open
subsets of the tori. Their complements contain only finitely many
prime divisors. Whenever $P_n$ is Laurent, its counterpart
$f_n$ can have poles only on the boundary, over rational
primes or along the finitely many omitted divisors in the
$x$ torus. Thus every pole of $f$ is periodic. Indeed a pole
with infinite orbit could visit the two finite lists only
finitely often. Choose $0\ne D\in A$ clearing the poles with
their multiplicities throughout their finite orbits, so that
$B_n=D f_n\in A$ for all $n$.
On the $y$ torus every irreducible Laurent factor of $P_n$ over $\Q$
outside its exceptional list has multiplicity bounded by the
largest absolute order in $\divi_A f$.

\step{Upper bounds}
For a Laurent polynomial $B$ let $\|B\|_{\ell^1}$ be the sum of the
absolute values of its coefficients and $U(B)$ the sum of the
widths of its support in the coordinate directions. If
$1+\deg B\le N$, its exponents are $O(N)$ and
\[ \log\|B\|_{\ell^1}\le m(B)+U(B)\log2,\qquad \log|B(x)|\le\log\|B\|_{\ell^1}+O_d(N\|\Log x\|). \]
The first inequality follows by factoring in one variable
and applying Jensen's formula successively \cite[\S2]{Entropy}.
With $B_{n+1}=(B_n\circ F)D/(\sigma D)$, integration gives
$m(B_{n+1})\le m(B_n)+O(d_n)$, since $\Log F$ is integrable.
Lemma~\ref{lem:degrees} gives $\log\|B_n\|_{\ell^1}\ll d_n$.
Composition with $Q$ and subtraction of $m(D\circ Q)$ give
$m(P_n)\le C d_n$. We also have, for fixed $j\ge0$ and almost
every $x\in(\C^\times)^d$,
\begin{equation}\label{eq:back}
 \limsup_{n\to\infty}\frac{\log |f_{n-j}(x)|}{d_n}
        \le C\theta^{-j}(1+\|\Log x\|),
\end{equation}
with $C$ independent of $j$.

\step{A subsequence of small measures}
Suppose $m(P_n)=o(d_n)$ along a subsequence of the indicated times.
Factor in the integral Laurent ring,
\[ P_n=R_n\prod_{\ell=1}^s H_\ell^{b_{\ell,n}}, \]
where the $H_\ell$ are primitive polynomial representatives of
the distinct exceptional irreducibles in the $y$ torus, with no
variable factors. We keep the entire monomial and the content
in $R_n$. Since $\deg P_n\asymp d_n$ for large $n$ by birationality,
the exponents of $P_n$ are $O(d_n)$. Widths add, so $b_{\ell,n}=O(d_n)$.
The coordinate minima of $R_n$ equal those of $P_n$, and all
its exponents are $O(d_n)$ as well.

Every nonzero integral Laurent polynomial has nonnegative measure.
Thus $m(R_n)=o(d_n)$. All its nonmonomial multiplicities over
$\Q$ are bounded. The variance estimate of
\cite[Lemma~2.5]{Entropy} now gives $\log\|R_n\|_{\ell^1}=o(d_n)$.
Moreover, for every $u$,
\begin{equation}\label{eq:small}
 \int_{\T^d}\big|\log|R_n(e^u z)|-h_{R_n}(u)\big|\,d\mu
       \le 2\log\|R_n\|_{\ell^1} .
\end{equation}
Indeed the expression inside the absolute value is bounded above
by $\log\|R_n\|_{\ell^1}$ and has nonnegative mean. To see the latter
choose a maximizing vertex and expose it by an integral direction.
Jensen's formula on the corresponding circles bounds the mean
below by the logarithm of that vertex coefficient after scaling.

Pass to a subsequence on which $b_{\ell,n}/d_n\to b_\ell$ and
the Newton polytopes of $R_n$ divided by $d_n$ converge to a
compact convex set $K$. Integrating \eqref{eq:small} over bounded
sets of radii gives convergence in $L^1_{\rm loc}$ on the
complex torus and, after further extraction, almost everywhere,
\[ d_n^{-1}\log|P_n(y)|\longrightarrow h_K(\Log y)+\sum_\ell b_\ell\log|H_\ell(y)| . \]

\step{Pulling the inequality backwards}
To record real powers, use the real vector space
$\Q(x)^\times\otimes_\Z\R$ with multiplication written additively.
Orders, weights and logarithms of absolute values extend
linearly. For $\alpha\in K$ let $g$ be represented in the $y$
chart by $y^\alpha\prod H_\ell^{b_\ell}$. Its logarithm is
bounded above by the preceding limit. Substitute
$y=Q^{-1}(F^{-j}(x))$. Since $P_n(y)=f_{n-j}(x)$ for $n\ge j$,
\eqref{eq:back} gives
\begin{equation}\label{eq:shrink}
 \log|\sigma^{-j}g(x)|\le C\theta^{-j}(1+\|\Log x\|)
       \qquad(j\ge0).
\end{equation}
Birational substitutions preserve null sets off proper algebraic
sets. By continuity the inequality holds wherever the factors
are finite and nonzero.

Write the left side in the $x$ chart as
$c_j+\langle v_j,\Log x\rangle+\sum_H a_{j,H}\log|H(x)|$,
where $H$ ranges over finitely many primitive irreducible
polynomials over $\Z$ of positive degree without variable
factors. Near a general smooth
point of each divisor, \eqref{eq:shrink} forces $a_{j,H}\ge0$.
Distinct rational irreducibles share no complex component.
Letting one modulus tend to zero and then to infinity with
generic remaining coordinates gives
\[ -(v_j)_i\le C\theta^{-j},\qquad (v_j)_i+\sum_H a_{j,H}\deg_{x_i}H\le C\theta^{-j}. \]
Thus $\|v_j\|$ and every $a_{j,H}$ are $O(\theta^{-j})$.

Under backward iteration each prime of infinite orbit
eventually leaves the boundary and is trivial on $\Q$.
Its coefficient in $\divi_A g$ then occurs among the
$a_{j,H}$ for all large $j$, so it vanishes. Thus
$\divi_A g$ is periodic, say of period $q$.
The kernel of the divisor map after tensoring with $\R$ is
$A^\times\otimes_\Z\R$ by flatness. Hence $w=\sigma^q g-g$
is a real combination of units. For $j\ge q$ the exponent
vector of $\sigma^{-j}w$ is $v_{j-q}-v_j=O_q(\theta^{-j})$.
Applying $\sigma^j$ on the unit space gives $w=0$ since
$\lambda_{\rm u}<\theta$.

Taking $j$ divisible by $q$ now shows that $g$ is a real
combination of rational constants. Unique factorization in $y$
forces $b_\ell=0$ for all $\ell$ and $\alpha=0$. This holds
for every $\alpha\in K$. Thus every exponent of $P_n$ is
$o(d_n)$ uniformly, contradicting $\deg P_n\asymp d_n$.
This proves Theorem~\ref{thm:chart}.

To see why invariance of the ring matters, take the birational map
$F(x,y,z)=((1+z)x^3/y,x,z)$. The first coordinate of $F^n$
is a monomial in $x,y$ times $(1+z)^{c_n}$, where
$c_{-1}=c_0=0$ and $c_{n+1}=3c_n-c_{n-1}+1$.
The homogeneous recurrence for $c_n+1$ gives $c_{-n-1}=c_n\ge0$
and exponential growth of $c_n$. All iterates are integral
Laurent in both directions. The first coordinate has exponential
degree growth and measure zero by Jensen's formula. In an
invariant Krull domain as in Theorem~\ref{thm:chart}, the orders
$c_n$ at $1+z$ would be bounded, since an automorphism permutes
the height-one primes.

\section{Weight functions and angular limits}

In this section $F$ has nonzero constant logarithmic Jacobian.
We call a function \emph{sublinear} if it is convex and positively
homogeneous. We write $\Lip$ for the Lipschitz constant.

\begin{lemma}\label{lem:substitution}
For a rational map $G$ with constant logarithmic Jacobian
$c\ne0$, the piecewise linear map $T_G$ is onto. Its matrices
on full-dimensional cones have determinant $c$, and
$h_{f\circ G}=h_f\circ T_G$. For $1\le p<\infty$ we have
\begin{equation}\label{eq:sub}
 \big\|\log|f\circ G|-h_f(\Log G)\big\|_{L^p(\T^d)}
 \ll_f 1+p+\log(1+\deg G)+\log^+|c|^{-1}.
\end{equation}
The same bound holds at all radii.
\end{lemma}

\begin{proof}
For generic $v$ the leading monomials of the coordinates of
$G$ have exponent matrix $N$. At $x_i=t^{v_i}$ the matrix
$J_G$ tends to $N$ as $t\to\infty$, so $\det N=c$.
Thus $Nv$ is generic for $f$ for almost all $v$, proving
the composition formula by substitution and continuity. Adjacent full-dimensional cones
map to opposite sides of their common image facet since the
determinants have the same sign. The image is closed and a
generic segment leaving it would have to cross such a facet.
This proves surjectivity.

We give the moment refinement of the logarithmic derivative
argument of \cite[\S1.2]{Gap}. Write $E_i=x_i\partial/\partial x_i$.
For any rational $B\ne0$ of degree at most $N$, $N\ge1$,
$\int|E_iB/B|^{1/2}\,d\mu\ll N$. Indeed, on each generic
coordinate circle the derivative is a signed sum of at most
$2N$ terms $z/(z-a)$. Their half moments are uniformly bounded,
by integration near the nearest point of the circle to $a$.
Hence $\|\log^+|E_iB/B|\|_p\ll\log(2N)+p$ by the exponential
tail bound after subtracting $2\log(2N)$.

Let $J$ be the logarithmic derivative matrix of $G$.
The chain rule expresses the column $((E_iB/B)\circ G)_i$
as $(J^{\mathsf T})^{-1}$ times the logarithmic derivative
column of $B\circ G$. Cofactors give the bound on the right
of \eqref{eq:sub} for the positive logarithms of these entries
for any fixed $B$, with constants depending on $B$.
For a polynomial $f$ choose an Euler derivation $E$ with
distinct eigenvalues on its $s$ monomials, nonzero except
possibly on constants. Use $B=E^j f$ for $0\le j<s-1$ and
multiply successive ratios. Inverting the Vandermonde matrix
gives the bound for $\log^+|(x^\alpha/f)\circ G|$ for each
$\alpha\in\supp f$. The other direction follows from the
triangle inequality. Subtraction proves the rational case.
Precomposition by a dilation proves uniformity in the radii.
\end{proof}

\subsection{Quantitative convergence}

Write $\E$ for expectation under $\mu$. Set
$L_j=\Log F^j(e^u z)$, $H_n=h_{f_n}/b_n$ and
$Y_n=Y_n^{\rm id}(e^u z)$. Lemma~\ref{lem:substitution}
applied to $F^j$ gives
\begin{equation}\label{eq:defect}
 \|L_{j+1}-T L_j\|_*+
 \big\|\log|f_j(e^u z)|-h_f(L_j)\big\|_*\ll_f j+1 ,
\end{equation}
since $\det J_{F^j}=(\det J_F)^j$ and $\deg F^j\le(\deg F)^j$.

We also need \eqref{eq:defect} after a fixed dominant rational
substitution $Q$. Write $L_j^Q=\Log(F^j\circ Q)(e^u z)$.
Now $\det J_{F^j\circ Q}=(\det J_F)^j\det J_Q$, so the cofactor
estimate in Lemma~\ref{lem:substitution} has the additional term
$\log^+|\det J_Q|^{-1}$. The lemma applied to the identity at
radius $u$ gives
\[ \|L_0^Q\|_*+\big\|\log|\det J_Q(e^u z)|\big\|_*\ll_Q 1+\|u\| . \]
Thus after substitution the right side of \eqref{eq:defect}
is $O_{f,Q}(j+1+\|u\|)$.

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Let $H_{n,j}=h_{f_{n-j}}/b_n$ for $0\le j\le n$.
Then $H_{n,j}\circ T^j=H_n$. For some $\theta>1$ we have
\[ \Lip H_{n,j}\ll d_{n-j}/b_n\ll\theta^{-j} . \]
The first bound follows from the exponents in the reduced
numerator and denominator. For $\lambda_f>1$ the second is
Lemma~\ref{lem:degrees}. If $\lambda_f=1$, take
$1<\theta<\liminf_n b_n^{1/n}$ and use $d_i\ll\theta^i$.
Since $H_{n,j+1}\circ T=H_{n,j}$, the difference
$H_{n,j+1}(L_{j+1})-H_{n,j}(L_j)$
is bounded in absolute value by
$C\theta^{-j}\|L_{j+1}-T L_j\|$. These bounds sum to a random
variable of bounded $\|\cdot\|_*$ norm uniformly in $u$.
At $j=n$ the difference between $Y_n$ and $H_{n,n}(L_n)$
has norm $O_f((n+1)/b_n)$ by \eqref{eq:defect}.
Thus for $1<\theta_0<\theta$,
\begin{equation}\label{eq:truncation}
 \sup_u\|Y_n-H_{n,j}(L_j)\|_*\ll \theta_0^{-j}
                    \qquad(0\le j\le n).
\end{equation}

In particular $Y_n-H_n(u)$ has bounded norm. If the means
converge, evaluation at $u=tv$ and division by $t$ show that
the limsup and liminf of $H_n(v)$ differ by $O(1/t)$ for
every $t>0$. This proves (2)$\Rightarrow$(1) and the asserted
recovery formula.

\step{Convergence after a dominant substitution}
Assume (1). For fixed $j$, surjectivity defines a unique
$H^{[j]}$ by $H^{[j]}\circ T^j=H$, since the approximants
are constant on the fibers of $T^j$. Then $H_{n,j}\to H^{[j]}$
uniformly on the sphere by equicontinuity. Repeating the proof
of \eqref{eq:truncation} after substitution gives
\[ \|Y_n^Q(e^u z)-H_{n,j}(L_j^Q)\|_*\ll_{f,Q}(1+\|u\|)\theta_0^{-j} . \]
For fixed $u$ the successive differences
have a common summable majorant, and the errors at $j=n$ are
summable as well. Hence almost everywhere
\[ Y_n^Q(e^u z)\longrightarrow Y^Q(e^u z)=\lim_{j\to\infty} H^{[j]}(L_j^Q) . \]
The same convergence holds in $\|\cdot\|_*$ after division by
$1+\|u\|$, uniformly in $u$. Indeed for fixed $j$ we have
$\|L_j^Q\|_*\ll_{j,Q}1+\|u\|$, and the tail after division is
$O_{f,Q}(\theta_0^{-j})$. This proves (3) for every $Q$.
Taking $Q=\mathrm{id}$ and integrating gives (2). For any fixed
$Q$, (3) implies (4) by integrating the probabilities of deviations
over bounded sets of radii.

Conversely suppose (4) holds. The functions $H_n$ are
uniformly Lipschitz and vanish at zero. Take two subsequential
limits $H,H'$ on the sphere. For $Q=\mathrm{id}$ the preceding
argument gives corresponding limits $Y,Y'$ almost everywhere
on the complex torus by Fubini. Dominant rational maps pull
back null sets to null sets, so (4) gives $Y\circ Q=Y'\circ Q$
almost everywhere. Over a dense Zariski open set $Q$ has
local inverse branches, so $Y=Y'$ almost everywhere. Applying Fubini and
\eqref{eq:truncation} at $j=0$ shows $|H(u)-H'(u)|\ll1$ for
almost every $u$. Continuity and homogeneity give $H=H'$,
which proves (1) by compactness.

\step{A quantitative comparison}
In the original coordinates let $\epsilon=\sup_{\|v\|=1}|H_n(v)-H_m(v)|$
and $N=\min(n,m)$. For some $a>0$,
\begin{equation}\label{eq:holder}
 \epsilon\le\sup_u\frac{|\E(Y_n-Y_m)|}{1+\|u\|}
 \le\sup_u\frac{\|Y_n-Y_m\|_*}{1+\|u\|}
 \ll\epsilon^a+\theta_0^{-N}.
\end{equation}
The first inequality follows by taking $u=tv$ as above.
For the upper bound in \eqref{eq:holder}, each $w$ has a
preimage under $T^j$ of norm at most $C^j\|w\|$ by the finite
list of inverse matrices. Hence
$|H_{n,j}(w)-H_{m,j}(w)|\le C^j\epsilon\|w\|$ for $j\le N$.
Also $\|L_j\|_*\ll C_1^j(1+\|u\|)$ by \eqref{eq:defect}.
Truncation at $j$ gives a bound $O(\theta_0^{-j}+(CC_1)^j\epsilon)$.
Take $CC_1>1$ and $a=\log\theta_0/\log(\theta_0 CC_1)$.
For $\epsilon>0$ choose the integer in $[0,N]$ nearest to
$\log(1/\epsilon)/\log(\theta_0 CC_1)$, and use $N$ if
$\epsilon=0$. The upper bound holds after substitution by
$Q$ as well, with an implied constant depending on $Q$.

\step{Laurent polynomials}
For Laurent polynomials the assertion about polytopes follows
by uniform convergence of support functions on the sphere.
At each radius the normalized logarithm of the maximum differs from
$H_n(u)$ by $O(1)$ uniformly in $u,n$. Indeed it lies between
$\E Y_n$ and $\E Y_n+U(f_n)\log2/b_n$ by the coefficient
bound applied after dilation. Thus convergence of the maxima
again gives (1).

For the converse fix $u$ and multiply $f_n(e^u z)$ by a monomial
in $z$ to obtain a polynomial $P$ of degree $D=O(b_n)$ without
changing the boundary moduli. For $0<s<1$, the one-variable
maximum principle on lines gives
$\max_{z\in\T^d}|P(sz)|\ge s^D\max_{z\in\T^d}|P(z)|$.
At a maximizing inner point, bound $\log|P|$ by the product
Poisson integral of its boundary values. For fixed $s$ the
densities are uniformly bounded. Thus the limsup of the
normalized boundary maxima in logarithmic scale is at most
the essential supremum of the angular limit plus $O(|\log s|)$.
Let $s$ increase to one. Almost everywhere convergence gives
the reverse inequality.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Several limiting shapes}\label{sec:shapes}

Suppose all positive iterates of $F$ have Laurent coordinates
and $\lambda>1$. Each coordinate of $T^n$ is a support
function by Lemma~\ref{lem:substitution}. In particular,
\[ \Lip(T^n)=O_d(D_n),\qquad D_n\asymp_d\max_{\|v\|=1}\|T^nv\| . \]
Indeed all exponents are $O(D_n)$, and the values on the signed
coordinate vectors bound the exponents. Clearing one common
monomial denominator gives the reverse degree bound.

\begin{maintheorem}\label{thm:group}
Suppose $F$ has nonzero constant logarithmic Jacobian, all
its positive iterates are Laurent and $D_n\asymp\lambda^n$
with $\lambda>1$. The subsequential limits of
$(T/\lambda)^n$, for uniform convergence on the unit sphere,
form a compact abelian group $\mathcal G$ under composition.
There is an element $g$ with dense powers in $\mathcal G$ and
for each $u$ a random vector $Z_u$, independent of $f$, such that
\[ \lambda^{-n}\log|f_n(e^u z)|=h_f(g^n Z_u(z))+o(1) . \]
The error tends to zero almost everywhere for each fixed $u$
and in $\|\cdot\|_*$ locally uniformly in $u$. In particular
$\lambda^{-n}m_u(f_n)$ differs by $o(1)$ from the value
of a continuous function on $\mathcal G$ at $g^n$.
If $\mathcal G$ is finite, for some $0<\delta<1$ the error
in the expansion is $O_f((1+\|u\|)\delta^n)$ in $\|\cdot\|_*$
and $O_{f,u,z}(\delta^n)$ almost everywhere at each fixed $u$.
\end{maintheorem}

\step{Passing from weights to logarithms}
We give the argument also for the scale $a_n=(n+1)^k\lambda^n$,
$k\ge0$, used below. Suppose $D_n\ll a_n$ and
$T^n/a_n-H_{g^n}\to0$ uniformly on the sphere, where $H_c$ is
a continuous family of positively homogeneous maps indexed by
a compact metrizable group $G$ with dense powers of $g$.
Every $c\in G$ is a limit of $g^n$ along unbounded indices.
Consequently the maps $H_c$ have a common Lipschitz bound
and $H_{cg^{-1}}\circ T=\lambda H_c$.

Define $Z_{c,u}=\lim_j\lambda^{-j}H_{cg^{-j}}(L_j)$.
Successive differences are bounded by
$C\lambda^{-j-1}\|L_{j+1}-TL_j\|$, summably in $\|\cdot\|_*$
by \eqref{eq:defect}. The bound is independent of $c$, so the
limit exists simultaneously for all $c$ outside a single null
set for each $u$ and depends continuously on $c$ in norm. The same majorants
bound the successive differences of $T^{n-j}L_j/a_n$ for
$0\le j\le n$, since $a_{n-i}/a_n\le\lambda^{-i}$.
For fixed $j$,
\[ T^{n-j}L_j/a_n-\lambda^{-j}H_{g^{n-j}}(L_j)\longrightarrow0 . \]
Letting $j$ increase proves $L_n/a_n-Z_{g^n,u}\to0$ almost
everywhere and in norm, locally uniformly in $u$ for the norm
estimate. Applying $h_f$ and \eqref{eq:defect} gives the
corresponding statement for $\log|f_n|$.

\step{Uniform convergence near the fixed set}
For an individual convergent orbit of a piecewise linear map $U$
with uniformly Lipschitz powers one can apply Lins
\cite[Theorem~4.2]{Lins} with the equivalent metric
$\sup_{j\ge0}\|U^jx-U^jy\|$. We need a rate uniform in the
starting direction.

\begin{lemma}\label{lem:finite}
Let $U$ be continuous and linear on each cone of a finite
polyhedral subdivision of $\R^d$. Suppose its powers have a
common Lipschitz bound and $U^n x$ converges to $E x$ for every
$x$. Then for some $0<\alpha<1$,
\[ \|U^n x-E x\|\ll \alpha^n\operatorname{dist}(x,\operatorname{Fix}U) . \]
\end{lemma}

\begin{proof}
Write $C=\operatorname{Fix}U$. We argue by induction on $d$,
the assertion being immediate in dimension zero. It suffices
to show that for some $m$,
$\operatorname{dist}(U^m x,C)\le\frac12\operatorname{dist}(x,C)$
on the unit sphere. Indeed one can then iterate by homogeneity
and use the common Lipschitz bound for the remaining steps.
Since $EU^n=E$ and $E$ is a Lipschitz retraction onto $C$,
we have $\|y-Ey\|\le(1+\Lip E)\operatorname{dist}(y,C)$.

Near any unit $w\in C$ we have $U(w+v)=w+A(v)$, where $A$
is continuous and linear on the cones tangent at $w$ to the
pieces containing $w$. Each of their matrices fixes $w$, so
$A(v+tw)=A(v)+tw$. The Lipschitz bound keeps all iterates of
$w+v$ in this neighborhood for sufficiently small $v$. Thus
$U^n(w+v)=w+A^n(v)$ there for every $n$. By homogeneity $A$
has convergent orbits and the same Lipschitz bound on all powers.

Pass to the quotient by $\R w$ with its Euclidean quotient
norm. The induced map has the same properties. Every fixed
coset consists of fixed points, since $A(v)=v+tw$ would give
$A^n(v)=v+ntw$. Hence distance to $\operatorname{Fix}A$ equals
distance to the fixed set in the quotient. Near $w$ this is
also the distance from $w+v$ to $C$, since nearest fixed points
lie in the neighborhood. Induction now gives geometric decay
there, with the initial distance as a factor.

Finitely many such neighborhoods cover the fixed points on the
sphere. Outside their union the starting distance is bounded
below and $U^n\to E$ uniformly by equicontinuity. This gives
the required $m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:group}]
Let $B=T/\lambda$. The closure of its powers for uniform
convergence on the sphere is compact by the common Lipschitz
bound. Composition is continuous there, so $\mathcal G$ is
a compact commutative semigroup. Given $a,b\in\mathcal G$,
take $B^{n_j}\to a$ and $B^{m_j}\to b$ with $m_j-n_j\to\infty$.
A subsequential limit $c$ of $B^{m_j-n_j}$ satisfies $ac=b$.
Thus $a\mathcal G=\mathcal G$ for every $a$. Choosing $e$ with
$ae=a$ shows that $e$ acts identically on $a\mathcal G$, and
every element has an inverse.

The identity $e$ is a retraction. For $g=Be\in\mathcal G$ we
have $g^n=B^n e$ and $B^n-g^n\to0$ since every limit $a$
satisfies $ae=a$. In particular the powers of $g$ are dense.
Apply the preceding argument with $k=0$ and $H_c=c$.
Since $Z_{c,u}=cZ_{e,u}$, we can take $Z_u=Z_{e,u}$.

If $g$ has order $p$, then $B^{pj}\to e$.
Lemma~\ref{lem:finite} applied to $B^p$ gives
$\|B^n v-g^n v\|\ll\alpha_1^n\|v\|$ for some $\alpha_1<1$.
In the comparison above take $j=\lfloor n/2\rfloor$. The two
tails have norm $O((j+1)\lambda^{-j})$ by \eqref{eq:defect},
and replacing $B^{n-j}$ by $g^{n-j}$ costs
$O(\alpha_1^{n-j}(1+\|u\|))$ since
$\|\lambda^{-j}L_j\|_*\ll 1+\|u\|$ by telescoping from time zero.
Increasing the geometric rate slightly makes the errors divided
by $\delta^n$ summable in norm, giving the almost everywhere
estimate as well.
\end{proof}

\subsection{A polynomial factor in the degree}

We can allow a polynomial factor in Theorem~\ref{thm:group}
when the successive linear pieces eventually repeat on a dense
set of orbits. The periods need not be bounded.

\begin{proposition}\label{prop:itinerary}
Suppose $F$ has nonzero constant logarithmic Jacobian,
all its positive iterates are Laurent and $\lambda>1$.
Suppose that for a dense set of $v\in\R^d$ one can choose
matrices $M_n$ of full-dimensional linear pieces of $T$ with
$T^{n+1}v=M_n T^n v$ so that $(M_n)$ is eventually periodic.
Then $D_n\asymp a_n=(n+1)^k\lambda^n$ for some integer
$0\le k<d$. There are a compact abelian group $G$ with dense
powers of an element $g$ and random vectors $Z_{c,u}$,
$c\in G$, continuous in $c$ in $\|\cdot\|_*$, such that
for every nonzero rational $f$,
\[ a_n^{-1}\log|f_n(e^u z)|=h_f(Z_{g^n,u}(z))+o(1) . \]
The error tends to zero almost everywhere at each fixed $u$
and in $\|\cdot\|_*$ locally uniformly in $u$.
\end{proposition}

\begin{proof}
Choose a countable dense set of such nonzero vectors. After
a finite initial segment each orbit is given by powers of a
period matrix followed by one of finitely many invertible
partial products. Jordan form gives
$\|T^n v\|\asymp_v (n+1)^{k_v}\lambda_v^n$ with $k_v<d$.
For the lower bound project onto a generalized eigenspace
with a largest contributing term.

Choose finitely many of the vectors whose convex hull contains
a ball about zero. The maximum of $\|T^n v\|$ over these
vectors is comparable to $D_n$, since their support values
bound every exponent. Thus the largest pair $(\lambda_v,k_v)$
in lexicographic order gives the asserted $(\lambda,k)$.

For every vector in the countable set, Jordan form and Fourier
expansion on residue classes now express $T^nv/a_n$ up to
$o(1)$ as a finite sum of vectors times $\zeta^n$, $|\zeta|=1$.
Let $g$ be the tuple of all these phases and $G$ the closure
of its powers in the product of circles. Evaluating the sums
at $c\in G$ defines $H_c(v)$ on the dense set. Every $c$
is a limit of $g^n$ along unbounded indices, so $H_c$ has the
same uniform Lipschitz bound as $T^n/a_n$. Extension by
continuity and finite approximation on the sphere give a
continuous family with $T^n/a_n-H_{g^n}\to0$ uniformly on
the sphere. The passage to logarithms in the proof of
Theorem~\ref{thm:group} now applies.
\end{proof}

\subsection{Positivity from one limiting direction}\label{sec:charts}

The proof of Theorem~\ref{thm:group} applies with $L_j^Q$
in place of $L_j$ by the estimate following \eqref{eq:defect}.
We now prove positivity without an invariant ring when the
limiting weight map has image a single ray.

\begin{proposition}\label{prop:positive}
Let $F$ satisfy the hypotheses of Theorem~\ref{thm:group} and
suppose that $\lambda^{-n}T^n\to rH$ on the unit sphere, with
$r\ne0$ and $H\ge0$ nonzero. Let $Q$ be any birational chart
over $\C$.
If $h_f(r)\ne0$ and $P_n=f_n\circ Q$ is integral Laurent
along an infinite sequence, then
\[ \lim_{n\to\infty}\lambda^{-n}m(P_n)>0 . \]
The limit is taken over all times. Integrality is required only
on the given sequence.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:group} the limit $rH$ is a retraction,
so $H(r)=1$ and $Tr=\lambda r$. On every torus
$\lambda^{-n}\Log(F^n\circ Q)$ converges almost everywhere and
in $L^1$ to $rY$ for some $Y\ge0$.
For each rational function $f\ne0$ we therefore have
\[ \lambda^{-n}\log|f_n\circ Q|\longrightarrow h_f(r)Y . \]
By Fubini the convergence holds almost everywhere on the complex
torus as well. Write $R=Q^{-1}\circ F\circ Q$. Shifting time
gives $Y\circ R=\lambda Y$ almost everywhere, since inverse
images of null sets under dominant rational maps are null.

\step{What a zero mean would imply}
The limiting mean is nonnegative by integrality on the given
subsequence. If it were zero, then $Y=0$ almost everywhere
on the unit torus. The Poisson estimate in the proof of
Theorem~\ref{thm:transfer} gives $\log\max_{\T^d}|P_n|=o(\lambda^n)$
along the Laurent subsequence. We have $\deg P_n\asymp\lambda^n$
by $h_{f_n}(r)=\lambda^n h_f(r)$, the upper degree bound and
birationality of $Q$. Thus $P_n$ has $O(\lambda^{nd})$ terms,
and Cauchy's inequality gives $\log\|P_n\|_{\ell^1}=o(\lambda^n)$.

Pass to a further subsequence along which the Newton polytopes
divided by $\lambda^n$ converge to $K$. The lower degree bound
gives $K\ne\{0\}$. By \eqref{eq:small} the support function
$V=h_K$ satisfies $V(\Log y)=h_f(r)Y(y)$ almost everywhere.
Since a nonzero support function takes a positive value,
$h_f(r)>0$. Thus $V\ge0$ and $0\in K$. For every $n$,
\begin{equation}\label{eq:rigid}
 V(\Log R^n(y))=\lambda^n V(\Log y)
\end{equation}
first almost everywhere, then by continuity wherever $R^n$
is regular with nonzero coordinates.

\step{Reflection in the unit torus}
Fix $n$ and a point $y\in\T^d$ where $R^n$ is regular with
nonzero coordinates. Write $v=\Log R^n(y)$ and
$K_v=\{a\in K:\langle a,v\rangle=V(v)\}$.
The one-sided directional derivative of $V$ at $v$ is $h_{K_v}$,
as one sees by taking limits of maximizers. Differentiate
\eqref{eq:rigid} along $ye^{tu}$ for $u\in\R^d$ and $t\downarrow0$.
With $B=\operatorname{Re}J_{R^n}(y)$ we get
\[ h_{K_v}(Bu)=\lambda^n h_K(u),\qquad B^{\mathsf T}K_v=\lambda^n K . \]
A linear image cannot increase dimension, so the face $K_v$
has the same dimension as $K$ and equals $K$. As $V(v)=0$,
every $a\in K$ satisfies $\langle a,\Log R^n(y)\rangle=0$.

Let $\iota y=1/\bar y$ coordinatewise. For $a\in K$ choose
local holomorphic logarithms and set $p=\sum_i a_i\log (R^n)_i$.
The holomorphic function $p(y)+\overline{p(\iota y)}$ vanishes
on an open subset of $\T^d$, hence in a neighborhood by the
identity theorem in each variable. Taking real parts gives
\[ \langle a,\Log R^n(y)+\Log R^n(\iota y)\rangle=0 . \]
By real analyticity this identity extends to the connected complement of the
zeros and poles of the coordinates and their reflections.

Divide by $\lambda^n$. The angular limits for the coordinates
of $Q^{-1}$ give $\lambda^{-n}\Log R^n(y)\to wY(y)$ almost
everywhere, where $w=T_{Q^{-1}}(r)$. The same holds at $\iota y$
since $\iota$ preserves null sets. Thus $w(Y(y)+Y(\iota y))$
is orthogonal to $K$. Taking limits in \eqref{eq:rigid}
at both points and using $Y\ge0$ gives
\[ 0=V(w)\big(Y(y)+Y(\iota y)\big)=V(\Log y)+V(-\Log y) . \]
By continuity every width of $K$ is zero, contradicting
$0\in K$ and $K\ne\{0\}$.
\end{proof}

Both the single ray and the scale $\lambda^n$ matter in
Proposition~\ref{prop:positive}. Write $(x,y,z,t)=(uz,vz,z,t)$ and take
\[ (u,v,z,t)\longmapsto\big(u^3/v,u,z^b[(1+u)(1+u^{-1})]^2/t,z\big),\qquad b=2,3 . \]
The logarithmic Jacobian is one. Write $u_j,z_j$ for the iterates
and $U_j,Z_j$ for their weights. Each $u_j$ is a nonconstant
monomial. Up to a monomial, $z_n$ is the product of
$[(1+u_j)(1+u_j^{-1})]^{2c_{n-j}}$ for $0\le j<n$,
where $c_0=0$, $c_1=1$ and $c_{j+1}=bc_j-c_{j-1}$.
The same argument works in reverse time. All coordinate
iterates are therefore integral Laurent of measure zero.

Let $\lambda=(3+\sqrt5)/2$ and write
$U_j=\lambda^j\ell+O(\lambda^{-j})$, where
$\ell=(\lambda U_0-U_{-1})/(\lambda-\lambda^{-1})$ and $U_{-1}$
is the weight of $v$. Since $U_j$ has eventually constant sign,
Proposition~\ref{prop:itinerary} applies. The binomials contribute
$2\sum_{j=0}^{n-1}c_{n-j}|U_j|$ to $Z_n$. For $b=2$ we have
$c_j=j$ and $\sum_{j\ge1}j\lambda^{-j}=1$, so in the original coordinates
\[ \lambda^{-n}T^n\longrightarrow(\ell+2|\ell|,\lambda^{-1}\ell+2|\ell|,2|\ell|,2\lambda^{-1}|\ell|) . \]
This gives two strictly positive rays. For $b=3$ we have
$c_j=(\lambda^j-\lambda^{-j})/(\lambda-\lambda^{-1})$,
so $(n\lambda^n)^{-1}T^n$ tends to
$2|\ell|(1,1,1,\lambda^{-1})/(\lambda-\lambda^{-1})$,
giving a single strictly positive ray.

\section{Expansion along periodic rays}\label{sec:rays}

We prove Theorem~\ref{thm:rays}. The argument rests on two
facts about $T$. Small two-dimensional minors make every
sufficiently fast periodic direction attracting. Convexity of
all the iterates bounds the number of such directions.

\subsection{A threshold from the linear pieces}

For $n\ge1$ let $w_n$ be the maximum of one and the operator
norms of $\bigwedge^2 N$ over the matrices $N$ of $T^n$ on
full-dimensional cones. Since all these matrices are nonsingular,
each full-dimensional piece of a composition comes from two
full-dimensional pieces. Thus $w_{n+m}\le w_nw_m$ and the limit
$b=\lim_n w_n^{1/(2n)}$ exists.

We have $b\le\sqrt{\lambda_2}$. In dimension one $b=1$.
For $d\ge2$ let $e_n$ denote the second projective degree of
$F^n$. We claim that each minor of order two has absolute
value at most $e_n$.
Choose an integral weight $v$ in the interior of the corresponding
cone with unique leading monomials. Substitute $x_i=t^{v_i}z_i$,
fix all but the two indicated $z_i$ at generic constants and
prescribe the two indicated coordinate values as $t^{(Nv)_j}c_j$ for
generic constants $c_j$. After division by the indicated powers
and passage to $t=\infty$, a nonsingular minor gives two
monomial equations. Their number of simple torus solutions is
the absolute determinant by integer diagonalization. These
solutions persist for large finite $t$ and under general
perturbations of the $d-2$ initial and two final hyperplanes
on the graph. This proves the bound, hence $w_n\ll_d e_n$
in dimension at least two.

By the degree comparison in Section~\ref{sec:shapes},
$\lambda$ is the exponential rate of $\max_{\|v\|=1}\|T^nv\|$.
We work under the weaker assumption $\lambda>b$. On the unit
sphere define the \emph{direction map} $S(v)=Tv/\|Tv\|$ and
$\phi(v)=\log\|Tv\|$. Then
$\log\|T^nv\|=\sum_{j=0}^{n-1}\phi(S^jv)$.

\begin{lemma}\label{lem:sink}
For $\gamma>b$ the periodic directions of rate at least
$\gamma$ form a finite set $E_\gamma$. Let $U$ be any open
set containing $E_\gamma$. For all sufficiently large $n$,
\[ S^jv\notin U\ \ (0\le j<n)\quad\Longrightarrow\quad \|T^n v\|\le \tfrac12\gamma^n \qquad(\|v\|=1) . \]
In particular some periodic ray has rate $\lambda$.
\end{lemma}

\begin{proof}
\step{Expansion contracts directions}
Fix $b<\beta<\xi$ and write $w_j\le C\beta^{2j}$.
Suppose $\|T^j v\|\ge\xi^j$ for $0\le j\le n$.
On a closed spherical ball about $v$ of radius independent
of $v,n$, we claim that for $0\le j\le n$,
\begin{equation}\label{eq:cap}
 \|T^j u\|\ge\tfrac12\xi^j,\qquad
 \Lip(S^j)\le 4C(\beta/\xi)^{2j}.
\end{equation}
Indeed the first inequality gives the second. On a piece with
matrix $N$ the derivative of $S^j$ in a unit tangent direction
$a$ has norm $\|Nu\wedge Na\|/\|Nu\|^2$. Integrate along
shortest arcs in the ball, subdividing at the walls. We use
spherical distance here. In turn, the Lipschitz bounds up to
time $j-1$ give
\[ \big|\log\|T^j u\|-\log\|T^j v\|\big|\le 4C\Lip(\phi)\operatorname{dist}(u,v)\sum_{k\ge0}(\beta/\xi)^{2k} . \]
Choose the radius so that this is less than $\log2$.
Induction proves \eqref{eq:cap}. In dimension one use a
ball consisting of a single point.

On a periodic cycle of rate at least $\gamma$ start where
the partial sums of $\phi-\log\gamma$ over one circuit are
smallest, including the empty sum. All forward sums from there
are nonnegative. Thus \eqref{eq:cap} with $\xi=\gamma$
places a ball of uniform radius in the basin of each cycle.
Distinct basins are disjoint, so there are only finitely
many such cycles.

\step{Closing a long segment}
By finiteness at every threshold above $b$, we can choose
$b<\beta<\xi<\gamma$ so that every periodic direction
of rate greater than $\beta$ belongs to $E_\gamma$.
Choose a radius $\delta>0$ for \eqref{eq:cap} small enough
that the closed $\delta$-neighborhood of $E_\gamma$ lies in $U$.

Suppose $\|T^n v\|>\gamma^n/2$. The selection argument of
Pliss, applied in reverse order \cite[Lemma~3.1]{ABV}, gives
at least $cn$ indices $0\le i<n$ for all large $n$, with
$c>0$ independent of $v,n$, for which
\[ \|T^j(S^iv)\|\ge\xi^j\qquad(0\le j\le n-i) . \]
Indeed set $s_i=\log\|T^i v\|-i\log\xi$ and
$m_i=\min_{i\le j\le n}s_j$. Whenever $m_{i+1}>m_i$ we have
$s_i=m_i$, which gives the stated inequalities. The increments
of $m_i$ are bounded by $\|\phi-\log\xi\|_\infty$, while
$m_n-m_0\ge n\log(\gamma/\xi)-\log2$.

Cover the sphere by finitely many balls of diameter less than
$\delta/2$. For large $n$ some ball contains two of the selected
directions $S^iv,S^{i+p}v$ with $p$ as large as we wish.
By \eqref{eq:cap}, $S^p$ maps the closed $\delta$-ball about
$S^iv$ into itself with Lipschitz constant less than $1/2$.
Its fixed point has rate at least $\xi\,2^{-1/p}>\beta$
for large $p$. Thus $S^iv\in U$.

Finally $\max_{\|v\|=1}\|T^nv\|\ge\lambda^n$ by
submultiplicativity. Taking $\gamma=\lambda$ and $U=\varnothing$
would contradict this bound if $E_\lambda$ were empty.
No rate can exceed $\lambda$.
\end{proof}

\subsection{Approximate orbits}

We give the estimate for approximate orbits, since the logarithms
of moduli satisfy just such a recurrence. Choose a threshold
$\gamma>b$ below $\lambda$ which is not a periodic rate. Label
the rays of rates above $\gamma$ by $i$. Scale their generators
so $Tr_i=\rho_i r_{\pi(i)}$, by choosing one length on each
cycle and propagating it around the cycle. Let $q$ be a common
multiple of the periods.

\begin{lemma}\label{lem:trap}
Suppose $v_n\in\R^d$ and
\[ \|v_0\|\le A,\qquad \|v_{n+1}-Tv_n\|\le A(n+1)^3\qquad(n\ge0). \]
There are numbers $a_i\ge0$ with at most one nonzero and
$\sum_i a_i\ll A$ such that
\begin{equation}\label{eq:trap}
 v_n=\sum_i a_i\rho_i^n r_{\pi^n(i)}+O_\gamma(A\gamma^n).
\end{equation}
For exact orbits the $a_i$ are continuous functions of $v_0$.
\end{lemma}

\begin{proof}
By homogeneity take $A=1$. Write $B=T/\gamma$ and $y_n=v_n/\gamma^n$.
The errors $y_{n+1}-By_n$ tend to zero and are bounded.
For every fixed $m$ we have $\|y_{n+m}-B^m y_n\|\le C_m$
by Lipschitz continuity.

\step{Near a periodic ray}
Choose a large multiple $m$ of $q$. Decompose $y=t r_i+z$
with $z\perp r_i$. Near the ray every closed piece of $B^m$
that meets a sufficiently small conic neighborhood contains
the ray. Its matrix $N$ satisfies $Nr_i=L_i r_i$ with
$L_i=(\rho_i/\gamma)^m>1$. The perpendicular part of $Nz$ has
norm at most $w_m\|z\|/(\gamma^{2m}L_i)$ by wedging with
$Nr_i$. Take $m$ so large that the factor is at most $1/4$
for every selected ray. In the
coordinates of $y_{n+m}=t' r_i+z'$ this gives
\begin{equation}\label{eq:local}
 |t'-L_i t|\le C(\|z\|+1),\qquad \|z'\|\le\|z\|/4+C .
\end{equation}
Choose disjoint open cones $t>0$, $\|z\|<\delta t$ about the rays,
then decrease $\delta$ and take $R$ large. For $t\ge R$ the
new point stays in the same cone and $t'\ge(1+L_i)t/2$.
For exact orbits the additive constants in \eqref{eq:local}
can be omitted, so each cone is invariant for $B^m$ at all
positive scales.

\step{Away from the selected rays}
Sample at multiples of $m$. Apply Lemma~\ref{lem:sink} to $T^m$
with threshold $\gamma^m$ and the union of the open cones on
the sphere. The minor bound for $T^m$ has threshold $b^m$,
and the periodic rates are the $m$th powers of those for $T$.
Thus for some $k\ge1$ we have $\|B^{mk}v\|\le1/2$ whenever
the first $k$ directions of a unit vector $v$ under $S^m$
avoid the cones.

Call the first sampled time inside one of the cones with $t\ge R$
the entrance time. Until entrance the sampled $y_n$ are bounded
by a uniform constant, including at entrance. Indeed, if the
first $k$ sampled points of a segment precede entrance and the
starting norm is sufficiently large, the final norm after $k$
steps is at most $3/4$ of the starting norm. Otherwise divide
a sequence of such segments by their starting norms tending to
infinity. A subsequence converges to an exact orbit segment
from a unit vector. Its points are nonzero by nonsingularity,
and its first $k$ directions avoid the open cones, contradicting
the preceding estimate. Bounded starting norms give bounded
segments of fixed length. Applying these bounds in groups of
$k$ steps proves the assertion.

\step{After entrance}
If there is no entrance, \eqref{eq:trap} holds with all $a_i=0$.
After entrance at time $n_0$ into the cone about ray $i$, the perpendicular
coordinates stay bounded by \eqref{eq:local}. The successive
longitudinal coordinates satisfy $t_{l+1}=L_i t_l+O(1)$.
Summing the geometric series gives $t_l=cL_i^l+O(1)$ with
$0<c\ll1$, since $t_l$ tends to infinity. Undoing the
normalization gives \eqref{eq:trap} with
$a_i=c(\gamma/\rho_i)^{n_0}$. Before entrance this term is
$O(\gamma^n)$ as required. The intervening times follow by
applying a bounded number of steps of $B$ with bounded error.

The coefficients are measurable in the orbit by the following
limit construction. Take multiples of $m$. After division by the
largest rate to the corresponding power the limits are uniform
when $A$ is bounded. A vector in a finite union of distinct rays
determines its nonnegative coefficient on each ray continuously
when at most one is nonzero. Subtract these leading terms and
repeat in decreasing order of rate. This proves uniqueness and, for exact orbits, continuity in
$v_0$ since the finite iterates are continuous.
\end{proof}

\subsection{Why at most two rays occur}

For exact orbits write $P(v)=\lim_{j\to\infty}\lambda^{-mj}T^{mj}v$
using an even multiple $m$ of the common step in the proof of
Lemma~\ref{lem:trap}. The image consists
of zero and the selected rays of maximal rate, each fixed
pointwise by $P$. Each coordinate is sublinear. The cone
$C=\{v:P(v)\le0\}$, with componentwise inequality, is closed,
convex and proper. Indeed a nonpositive sublinear function on
all of $\R^d$ is zero.

The complement of $C$ is a union of open halfspaces through
the origin. It is connected unless $C$ is a hyperplane. In
fact two such halfspaces intersect unless their normals are
opposite, and a third nonparallel normal connects opposite
halfspaces. On each component the direction of $P(v)$ is
constant by continuity. On the interior of $C$ each coordinate
either vanishes throughout or is strictly negative throughout,
by convexity. This gives at most one further direction if the
interior is nonempty. On the boundary, continuity gives no
new nonzero directions. Thus at most two rays have maximal rate.

If there are two, $P$ is nonzero on a dense open set. When
$C$ has interior, one of the two directions must occur there.
No slower selected cycle is possible, since it would have
an open basin on which $P=0$. If there is just one maximal
ray, write $P=rH$ with $H\ge0$ nonzero. Some component of $r$
is positive, so $H$ is sublinear. A negative component would
make $-H$ sublinear too, which is impossible. Thus $r\ge0$
and $C=\{H=0\}$.

Suppose a slower selected cycle exists. Its open basin lies
in $C$. Let $\rho$ be the largest rate below $\lambda$ among
the selected rays. The continuous function
\[ P'(v)=\lim_{j\to\infty}\rho^{-mj} \big(T^{mj}v-\lambda^{mj}P(v)\big) \]
vanishes off $C$ and on its boundary by Lemma~\ref{lem:trap}.
Its coordinates are sublinear on $C$, by restriction before
taking limits. If $C$ is not a halfspace, choose $w$ outside
$C\cup(-C)$, using two independent supporting normals. Every
interior point lies on a bounded chord of $C$ parallel to $w$.
Thus $P'\le0$ on $C$ and some coordinate is strictly negative
throughout the interior. This gives exactly one secondary ray
and excludes any further open basin.

It remains to exclude a halfspace $C=\{\ell\le0\}$ in this
last case, with $\ell$ linear. Subadditivity and vanishing on
$\ker\ell$ give $H=c\ell_+$ and $P'=s(-\ell)_+$, where
$t_+=\max(t,0)$ and $c>0$. Hence the secondary ray is unique
and $Ts=\rho s$. Since $P$ commutes with $T$, $H\circ T=\lambda H$
and $C$ is forward invariant. On $C$ the limit defining $P'$
commutes with $T$, so $\ell\circ T=\rho\ell$ there. On the other side
$\ell\circ T=\lambda\ell$. The matrices on the two sides at
a generic point of $\ker\ell$ agree on that hyperplane and
preserve it. Their determinants are equal and nonzero, so the
induced factors on the quotient agree. This contradicts
$\rho<\lambda$.

We can take $\gamma$ arbitrarily close to $b$ from above by
Lemma~\ref{lem:sink}. Thus there are at most two periodic rays
of rate greater than $b$ in total.

\subsection{From rays to measures}

For fixed $u$ take $v_n=L_n$ in Lemma~\ref{lem:trap}. By
\eqref{eq:defect} the random variable
\[ A=1+\|u\|+\sum_{n\ge0}(n+1)^{-3}\|L_{n+1}-T L_n\| \]
satisfies $\|A\|_*\ll1+\|u\|$. Choose $\gamma$ strictly between
$b$ and the smallest rate above $b$, with $\gamma<\eta$.
The coefficients $G_{i,u}=a_i$ are measurable by the successive
limit construction. Uniqueness makes them independent of
$\gamma$. Since at most one term is nonzero, positive homogeneity
and the Lipschitz bound for $h_f$ give \eqref{eq:expansion} after
one more application of \eqref{eq:defect}. Indeed the sum of
$\eta^{-n}$ times the absolute errors in that application has
finite $\|\cdot\|_*$ norm. This proves Theorem~\ref{thm:rays}
with $b$ in place of $\sqrt{\lambda_2}$. To use any larger
threshold below $\lambda$, discard the terms of rate at most
that threshold.

\section{A common leading term in every chart}

We compare the Newton polytopes of $G$ and $R\circ G$ by
restricting both maps to moving rational curves. For $G=F^n$
the comparison gives two independent results. In
Theorem~\ref{thm:one} we use widths in two directions to
decide when two periodic rays can occur. In
Theorem~\ref{thm:shape} we use all directions to find the
limiting shape. We then combine the two results to study
individual Newton polytopes and the ratio of measure to degree.

\subsection{Degrees on moving curves}

Work over $\C$. Let $G\colon\PP^d\dashrightarrow\PP^d$ be
dominant, $d\ge2$, and let $R\colon\PP^d\dashrightarrow\PP^k$
be a rational map. Write $e=\deg_2 G$ for the degree of the strict inverse image of
a general linear subspace of codimension two, and let
\[ h=\deg R,\qquad \beta=\frac{\deg(R\circ G)}{\deg G},\qquad 0\le\beta\le h . \]
On a general line the degrees of $R\circ G$ and $G$ are in
the ratio $\beta$. We compare their degrees on a general
member of a family of rational curves covering a dense open
set. We count degrees on the parametrizing line, including
the degree of the parametrization. Write $C_d=2^{d-1}-1$.

\begin{lemma}\label{lem:curve}
Let $\gamma\colon\PP^d\times\PP^1\dashrightarrow\PP^d$
be dominant, with $\gamma_z(s)=\gamma(z,s)$ nonconstant
for general $z$. Then for general $z$,
\[ \big|\deg(R\circ G\circ\gamma_z)-\beta\deg(G\circ\gamma_z)\big|\le C_d h\sqrt e\,\deg\gamma_z . \]
\end{lemma}

\begin{proof}
On a common resolution of the maps from $\PP^d\times\PP^1$
let $H,L,A,B$ be the hyperplane pullbacks for the first
projection, $\gamma$, $G\circ\gamma$ and $R\circ G\circ\gamma$,
respectively. These classes are nef. Set $V=B-\beta A$. The intersection
$VH^d$ is the degree difference in the statement, whereas
$VHL^{d-1}$ vanishes by the definition of $\beta$. We pass
from the first intersection to the second by replacing one
factor $H$ at a time by $L$. For a similar argument with
exact proportionality see Dang and Favre
\cite[proof of Theorem~3.23]{DF}.
Write
\[ c_j=H^{d+1-j}L^j\quad(0\le j\le d),\qquad t_i=\frac{VH^{d-i}L^i}{c_{i+1}}\quad(0\le i\le d-1) . \]
We have $c_0=0$ and $c_1=\deg\gamma_z>0$, since a general
fiber of the first projection avoids the exceptional image
of the resolution. Also $c_d>0$. Indeed $c_d$ is the $H$-degree
of a general fiber of $\gamma$. The first projection is
nonconstant on this fiber since
$(z,s)\mapsto(z,\gamma_z(s))$ is generically finite onto
its image. Applying log-concavity to ample approximations of
$H,L$ and passing to the limit gives
$c_j^{d-1}\ge c_1^{d-j}c_d^{j-1}>0$ for $1\le j\le d$.

We must show that $|t_0|\le C_d h\sqrt e$. At the other end,
$t_{d-1}=0$. In fact the pushforward of $H$ to the graph
of $(G,R\circ G)$ over $\PP^d$ is $c_d$ times its fundamental
class, as we see by intersecting with $L^d$. Hence
$AHL^{d-1}=c_d\deg G$ and $BHL^{d-1}=c_d\deg(R\circ G)$.

\step{The second projective degree}
Fix $0\le i\le d-2$ and write $[D,E]=DEH^{d-1-i}L^i$.
The projective space case of Truong's strict transform estimate
\cite[(4.3) and the proof of Lemma~4.5]{Truong} gives
$[A,A]\le e[L,L]$. To see why the constant is one, take a general linear subspace
$\Lambda$ of codimension two. Let $Z$ be the closure in
$\PP^d$ of its inverse image on the regular locus of $G$,
so $\deg Z=e$. Choose a dense open set $U\subseteq\PP^d$
over which the resolved map $\gamma$ is smooth and on which
$G$ is regular. Every component of the inverse image of
$\Lambda$ under the resolved map $G\circ\gamma$ meets
$\gamma^{-1}(U)$, since two general hyperplanes cut the
complement to codimension at least three.

Thus $A^2$ is represented by the closure of
$\gamma^{-1}(Z\cap U)$. The inverse images of general
projective translates of $Z$ have class $eL^2$. As the
translations tend to the identity along a general curve,
the limiting cycle contains this closure with its multiplicities.
Indeed the translated family remains flat over the parameter
curve after smooth pullback on $\gamma^{-1}(U)$.
Intersecting with the remaining nef classes gives the inequality.

Removing the fixed divisor of the pulled-back linear system
for $R$ shows that $hA-B$ is effective. Thus $[A,B]\le h[A,A]$.
Since $[B,B]\ge0$ and $0\le\beta\le h$,
\[ [V,V]\ge(\beta^2-2h\beta)[A,A]\ge-h^2e[L,L] . \]

\step{Consecutive intersections}
The mixed Hodge index theorem gives positive index at most
one for $[\,,\,]$. This follows by ample approximation and
the Hodge index theorem on a smooth surface section.
See also Hu \cite[Proposition~2.2]{Hu} and the related
four-point inequality of Hu and Jiang \cite[Theorem~2.10]{HJ}.
Since $[L,L]=c_{i+2}>0$, the negative pairing is positive
semidefinite on $L^\perp$. The class $W=V-t_{i+1}L$ lies in
$L^\perp$. Applying Cauchy--Schwarz there to $W$ and the
orthogonal projection of $H$ gives
\[ c_{i+1}^2(t_i-t_{i+1})^2=[W,H]^2\le \big(t_{i+1}^2c_{i+2}-[V,V]\big) \left(\frac{c_{i+1}^2}{c_{i+2}}-c_i\right) . \]
Thus $|t_i-t_{i+1}|\le\sqrt{t_{i+1}^2+h^2 e}$ and
$|t_i|\le2|t_{i+1}|+h\sqrt e$. Descending induction from
$t_{d-1}=0$ proves the lemma.
\end{proof}

\step{From degrees to support functions}
For a rational map $U$ from $\PP^d$ to a projective space
we dehomogenize a reduced tuple at $[1:x_1:\cdots:x_d]$.
The \emph{joint Newton polytope}
$\mathcal N(U)$ is the convex hull of the union of the supports
of the resulting polynomials, or equivalently the Newton
polytope of a general linear combination. Write $p_U$ for its
support function. With $\varepsilon_i$ the coordinate vectors
and $\mathbf1=\sum_i\varepsilon_i$, we have
\[ p_U(-\varepsilon_i)=0,\qquad p_U(\mathbf1)=\deg U,\qquad p_{\rm id}(v)=\max(0,v_1,\ldots,v_d) . \]
The first two identities follow because no coordinate divides
the whole homogeneous tuple.

\begin{proposition}\label{prop:shape}
For every dominant rational self-map $Q$ of $\PP^d$,
\[ d_{\rm H}\big(\mathcal N(R\circ G\circ Q),\,\beta\mathcal N(G\circ Q)\big) \le 3 C_d(\deg R)(\deg Q)\sqrt{\deg_2 G} , \]
where $d_{\rm H}$ denotes Euclidean Hausdorff distance.
\end{proposition}

\begin{proof}
We recover a support value from the degree on a rational curve.
For $0\ne v\in\Z^d$ adjoin $v_0=0$ and set
$t=-\min_{0\le i\le d}v_i$. Choose distinct $u_0,\ldots,u_d\in\C$.
For $z=[z_0:\cdots:z_d]$ consider
\[ \alpha_z(s)=[z_0(s-u_0)^{v_0+t}:\cdots:z_d(s-u_d)^{v_d+t}] . \]
For each fixed $U$ as above and general $z\in\PP^d$,
\begin{equation}\label{eq:curve}
 \deg(U\circ\alpha_z)=p_U(v)+t\deg U .
\end{equation}
Indeed a monomial with affine exponent $a$ in the reduced
tuple has degree $\langle a,v\rangle+t\deg U$ after substitution
in the homogeneous coordinates. General $z$ prevents cancellation
of the leading terms. There is no common finite zero. At $s=u_i$
the curve meets a general point of the $i$th coordinate hyperplane
or of the torus, and the base locus has codimension at least two.
For every other $s$ the set of $z$ mapping into the base locus
also has codimension at least two, so its union over these $s$
has dimension at most $d-1$.

Take $\gamma_z=Q\circ\alpha_z$. This family is dominant and
a general member is nonconstant since $Q$ is generically
finite. Write $\psi=p_{R\circ G\circ Q}-\beta p_{G\circ Q}$.
By Lemma~\ref{lem:curve} and \eqref{eq:curve},
\[ |\psi(v)+t\psi(\mathbf1)|\le C_d h\sqrt e\,\big(p_Q(v)+t\deg Q\big) . \]
At $v=\mathbf1$ this gives $|\psi(\mathbf1)|\le
C_d h\sqrt e\,\deg Q$. Since $t\le\|v\|$ and
$p_Q(v)\le(\deg Q)\|v\|$, we get the claimed bound for
$|\psi(v)|/\|v\|$. By homogeneity and continuity it holds for
all nonzero real $v$. The supremum norm $\|\psi\|_\infty$ on
the unit sphere equals the Hausdorff distance in the statement.
\end{proof}

\subsection{Units and periodic rays}

Return to a birational map $F$ over $\Q$ and a Krull domain
$\Z[x]\subseteq A\subseteq\Z[x^{\pm1}]$ with $\sigma A=A$.
In particular all iterates in both directions are Laurent.
Recall that $\lambda_{\rm u}$ is the spectral radius on the real
span of the unit exponents.

\begin{maintheorem}\label{thm:one}
Suppose $F$ has nonzero constant logarithmic Jacobian and
$\lambda^2>\lambda_2$.

\emph{If $\lambda_{\rm u}=\lambda$}, there are two periodic rays of
rate $\lambda$. On the unit torus, for every $f\in\C(x)^\times$
and $\tau>\max(1,\lambda_2/\lambda)$,
\[ \big\|\log|f_n|\big\|_*\ll_{f,\tau}\tau^n . \]

\emph{If $\lambda_{\rm u}<\lambda$}, there is exactly one periodic
ray of rate greater than $\sqrt{\lambda_2}$. Write its generator
$r\ge0$ with $\max_i r_i=1$. Then $Tr=\lambda r$.
For every fixed birational chart $x=Q(y)$ over $\C$ there is
a nonnegative function $G_Q$ on $\T^d$ such that for each
$f\in\C(x)^\times$ and $\eta>\sqrt{\lambda_2}$, almost everywhere,
\[ \log|f_n(Q(y))|=\lambda^n h_f(r)G_Q(y)+O_{f,Q,\eta,y}(\eta^n) . \]
The implied constant has a finite exponential moment.
Write $c_Q=\int G_Q\,d\mu$. If some $f\in\C(x)^\times$ with
$h_f(r)\ne0$ has $f_n\circ Q$ integral Laurent at infinitely
many times, then $c_Q>0$. In particular $c_{\rm id}>0$.

For $0\ne f\in A$ we have $h_f(r)\ge0$ and
\[ \deg f_n=h_f(r)D_n+O_{f,\eta}(\eta^n),\qquad m(f_n)=c_{\rm id}h_f(r)\lambda^n+O_{f,\eta}(\eta^n). \]
If $f$ is nonconstant and $h_f(r)=0$, then $\lambda_f\le\lambda_2/\lambda$.
\end{maintheorem}

If there are two rays above the threshold, we will find a
linear form $\ell\ne0$ with $\ell\circ T^2=\lambda^2\ell$.
We first use Newton polytopes to find its kernel, then angular
limits to show that $\ell$ comes from units.

\step{Cancellation in coordinate pencils}
We record how to apply Proposition~\ref{prop:shape} to
Laurent coordinates. Fix a sufficiently large even $k$ so that
for all $i,j$ the divisors of $x_i$ and $\sigma^k x_j$ in $A$
have no common prime of infinite orbit. Such a $k$ exists
since an infinite orbit visits a finite set only finitely often.
For any one of the tuples
\[ [1:x_1:\cdots:x_d],\qquad [1:x_i],\qquad [x_i:\sigma^k x_j] \]
let $R$ be the corresponding rational map and $p$ the maximum
of the weights of its entries before cancellation. Then for
some linear form $\ell_n$ depending on the tuple,
\begin{equation}\label{eq:pencil}
 p\circ T^n=p_{R\circ F^n}+\ell_n+O_F(1)
 \qquad\text{on the unit sphere}.
\end{equation}
Indeed the left side is the maximum weight after substitution
by Lemma~\ref{lem:substitution}. Clearing monomials changes it
by a linear form. Only the last pair can have a common nonunit
Laurent factor. The common prime divisors of $\sigma^n x_i$
and $\sigma^{n+k}x_j$ in $A$ belong to finitely many periodic
orbits and have bounded orders. After localization their
greatest common divisor therefore belongs to a finite list
up to monomials and scalars. This gives the bounded error.

\begin{proof}[Proof of Theorem~\ref{thm:one}]
The logarithmic Jacobian is $\pm1$. Indeed, by
Lemma~\ref{lem:substitution} applied to $F$ and $F^{-1}$,
both the constant and its reciprocal are integers.
Apply Lemma~\ref{lem:trap} with threshold just above
$\sqrt{\lambda_2}$ and below every periodic rate larger
than $\sqrt{\lambda_2}$. By Theorem~\ref{thm:rays} the periods
are at most two. Write $P=\lim_{j\to\infty}\lambda^{-2j}T^{2j}$.
Its image consists of zero and the rays of maximal rate.
Here $d\ge2$, since a birational map of $\PP^1$ has degree
one. Write $q=p_{\rm id}$.

\step{Units of maximal rate}
If $\lambda_{\rm u}=\lambda$, there is a nonzero real linear form
$\ell$ in the span of the unit exponents with
$\ell\circ T=\pm\lambda\ell$. Indeed, taking weights turns
an eigenvector of the action on the complex span of the unit
exponents into an eigenform for every linear piece of $T$.
A nonreal eigenvalue of modulus $\lambda$ would give two
independent conjugate forms. Each matrix of $T^n$ would then
have eigenvalue $\lambda^{2n}$ on its exterior square, contrary
to $w_n\ll e_n$ in Section~\ref{sec:rays}. Since $\ell\circ P=\ell$,
the image of $P$ meets both open halfspaces. Thus there are two
rays of rate $\lambda$.

On $\ker\ell$ we have $\Lip(T^j|_{\ker\ell})\ll e_j/\lambda^j$,
where $e_j$ is the second projective degree and $e_0=1$.
Indeed choose $\ell(w)=1$. For $v\in\ker\ell$ and a matrix
$N$ of $T^j$, contracting $Nw\wedge Nv$ by $\ell$ gives
$\pm\lambda^j Nv$. The minor bound proves the estimate on
each piece and hence on segments in $\ker\ell$. On the unit
torus $L_j=\Log F^j(z)$ belongs to $\ker\ell$ since every
iterated unit has modulus one. Telescoping from $L_0=0$
and using \eqref{eq:defect} gives
\[ \|L_n\|_*\ll\sum_{j=0}^{n-1}(n-j)e_j/\lambda^j\ll_\tau\tau^n . \]
Another application of \eqref{eq:defect} proves the stated
bound for $f_n$.

\step{Two rays force a hyperplane}
Conversely, suppose there are two periodic rays of rate greater
than $\sqrt{\lambda_2}$. We claim that both have rate $\lambda$
and that $P$ vanishes on a hyperplane.
Let $C=\{P\le0\}$. If its complement is disconnected, then
$C$ is a hyperplane by Section~\ref{sec:rays}. A slower ray
would require an open basin in $C$, and the two halfspaces
map to distinct rays. Continuity gives $P=0$ on $C$.

Otherwise Section~\ref{sec:rays} gives generators $r,s$ of
rates $\lambda,\rho$ with $\max_i r_i=1$, $s\le0$ and
$\sqrt{\lambda_2}<\rho\le\lambda$. For even $n$ write
\begin{equation}\label{eq:tworays}
 T^n v=\lambda^n rH(v)+\rho^n sK(v)+O_\eta(\eta^n\|v\|),
 \qquad \sqrt{\lambda_2}<\eta<\rho ,
\end{equation}
by Lemma~\ref{lem:trap}. Here $H,K\ge0$ are continuous,
$HK=0$, $H>0$ off $C$ and $K>0$ in its nonempty interior.
If $C$ is a halfspace, Section~\ref{sec:rays} excludes
$\rho<\lambda$ and $P$ vanishes on its boundary by continuity.

\step{Two widths}
Suppose then that $C$ is not a halfspace. We have $q(r)=1$
and $q(s)=0$. To detect the second ray choose $i$ with $s_i<0$
and use the pencil $R=[x_i:\sigma^k x_i]$ above. Its maximum
weight $p$ satisfies $p(s)=\max(s_i,\rho^k s_i)=s_i<0$.

Write $W_w h=h(w)+h(-w)$. For a support function this is the
width in direction $w$. It is unchanged by adding a linear
form, so the translations in \eqref{eq:pencil} disappear.

Set $\beta_n=\deg(R\circ F^n)/D_n$. Proposition~\ref{prop:shape}
with $G=F^n$ and $Q=\mathrm{id}$ now gives, for each fixed $w$,
\[ W_w(p\circ T^n)-\beta_n W_w(q\circ T^n)=O_w(\sqrt{e_n}) . \]
Here $\sqrt{e_n}\ll_\eta\eta^n$ and $0\le\beta_n\le\deg R$.
Since $HK=0$, substituting \eqref{eq:tworays} gives, for even $n$,
\[ (p(r)-\beta_n)\lambda^n W_w H+p(s)\rho^n W_w K=O_{w,\eta}(\eta^n) . \]
Choose $u\notin C\cup(-C)$ as in Section~\ref{sec:rays}.
Then $W_u H>0$ and $W_u K=0$, so
$(p(r)-\beta_n)\lambda^n=O_\eta(\eta^n)$. Now take
$v\in\operatorname{int}C$. Since $W_v K>0$ and $p(s)<0$,
the same estimate forces $\rho^n=O_\eta(\eta^n)$, a
contradiction.

Thus both rates are $\lambda$ and $P$ vanishes on a hyperplane
$\ker\ell$. By subadditivity each coordinate of $P$ is invariant
under translation by $\ker\ell$. Thus $P$ factors through $\ell$.
Since the two open halfspaces map to distinct rays, homogeneity
gives $P(v)=P(w)$ exactly when $\ell(v)=\ell(w)$. Applying
this to $P(T^2v)=P(\lambda^2v)$ gives
$\ell\circ T^2=\lambda^2\ell$. Iterating and passing to the
limit, we get $\ell\circ P=\ell$.

\step{The linear form comes from units}
We show that the limiting logarithms are almost everywhere
constant on each torus of fixed radii. Let
\[ Y(x)=\lim_{n\to\infty}\lambda^{-2n}\Log F^{2n}(x) . \]
This limit exists almost everywhere and in $L^1$ on each
such torus by Theorem~\ref{thm:transfer}. Indeed the weights
converge to $P$, and $D_n\ll\lambda^n$ by Lemma~\ref{lem:trap}
and Section~\ref{sec:shapes}.

Choose a matrix $M$ of a full-dimensional piece of $T^2$.
It is unimodular, with $\ell M=\lambda^2\ell$. Hence $M^{-N}$
contracts the $\ell$ coordinate. For $N\ge0$ substitute
$z^{M^{-N}}$ for $z$ on $\T^d$, using the rows as exponents.
This automorphism preserves Haar measure. Fix $u\in\R^d$.
For $B=\sigma^{2n}x_i$ and $X=\log|B(e^u z)|$, the coefficient
bound in Section~1 applied after substitution gives
\[ \|X-\E X\|_{L^1}\le 2\log 2\sum_j\big(h_B(M^{-N}\varepsilon_j)+h_B(-M^{-N}\varepsilon_j)\big) . \]
Indeed the sum is the total coordinate width after substitution.
The coefficient bound controls the positive part of $X-\E X$,
whose integral is half the $L^1$ norm. Divide by $\lambda^{2n}$
and let $n\to\infty$ with $N$ fixed. Since $P$ factors through
$\ell$, the rescaled sum tends to
$\lambda^{-2N}\sum_j(P_i(\varepsilon_j)+P_i(-\varepsilon_j))$.
Letting $N\to\infty$ proves the claim.

By \eqref{eq:truncation} at $j=0$ the mean of $Y(e^u z)$
differs from $P(u)$ by $O(1)$ uniformly in $u$. Since
$\ell\circ P=\ell$, Fubini gives
$\ell(Y(x))=\ell(\Log x)+O(1)$ almost everywhere on the
complex torus. Birationality preserves null sets off proper
algebraic subsets, so $Y\circ F^{2k}=\lambda^{2k}Y$ almost
everywhere for each $k\ge1$. Consequently
\[ \ell(\Log F^{2k}(x))=\lambda^{2k}\ell(\Log x)+O_k(1) . \]
The left side is the logarithm of the modulus of $\sigma^{2k}U$,
where $U=x^\ell$ in $\Q(x)^\times\otimes_\Z\R$ as in Section~1.
It is essentially bounded near each point of the complex torus.
A nonzero order along a divisor would contradict this bound
on sets of positive measure near a general smooth point.

After localization, every nonboundary prime of height one
whose valuation is trivial on $\Q$ gives a torus divisor.
Thus none occurs in $\sigma^{2k}\divi_A U$. Primes over
rational primes are periodic. Any prime of infinite orbit
in $\divi_A U$ would therefore have to stay in the finite
boundary at every even time. This proves that $\divi_A U$
is periodic. For some even $k>0$, $\sigma^k U-U$
is a real combination of units. Its weight is $(\lambda^k-1)\ell$,
so $\ell$ lies in the span of the unit exponents. Since
$\ell\circ T^2=\lambda^2\ell$, we obtain $\lambda_{\rm u}=\lambda$.

\step{A single ray}
If $\lambda_{\rm u}<\lambda$, only one ray remains, and $r\ge0$
by Theorem~\ref{thm:rays}. Normalize $\max_i r_i=1$
and write $P=rH$. The proof of \eqref{eq:expansion} applies
to $\Log(F^n\circ Q)(y)$ by Section~\ref{sec:charts}.
Proposition~\ref{prop:positive} gives the positivity assertion.
In the original chart use any coordinate with $r_i=1$.
For $0\ne f\in A$ the rescaled support functions converge to
$h_f(r)H$. Since $H$ is sublinear, nonnegative and nonzero,
this is sublinear only if $h_f(r)\ge0$. Clearing the monomial
denominator of $F^n$ expresses $D_n$ as the sum of $q\circ T^n$
at $-\varepsilon_1,\ldots,-\varepsilon_d$ and $\mathbf1$. Hence
\[ D_n=c_D\lambda^n+O_\eta(\eta^n),\qquad c_D=H(\mathbf1)+\sum_i H(-\varepsilon_i) . \]
For the single Laurent function $f_n$ use $\max(0,h_{f_n})$
in the same sum. Lemma~\ref{lem:trap} gives the degree estimate,
and integration gives the measure estimate. If $h_f(r)=0$,
taking $\eta<\lambda$ gives $\lambda_f<\lambda$. The stronger
bound now follows from Lemma~\ref{lem:degrees}.
\end{proof}

The degree formula in Theorem~\ref{thm:one} uses the Laurent
property. For $r_i=1$ the rational function $1+1/x_i$ has
weight zero at $r$, although its iterates have the same
degrees as those of $x_i$. To handle rational functions we
study the numerator and denominator together.

\subsection{Newton polytopes of projective maps}

We now allow $F$ to be any dominant rational self-map of
$\PP^d$ over $\C$.

\begin{maintheorem}\label{thm:shape}
Suppose $d\ge2$ and $\lambda^2>\lambda_2$. For each rational
map $R\colon\PP^d\dashrightarrow\PP^k$ the limit
$b_R=\lim_n\deg(R\circ F^n)/D_n$ exists. For each dominant
rational self-map $Q$ of $\PP^d$ there is a compact convex
set $\mathcal K_Q\ne\{0\}$ such that for every $R$,
\[ d_{\rm H}\big(\mathcal N(R\circ F^n\circ Q),\, b_R\lambda^n\mathcal K_Q\big) \ll_F(\deg R)(\deg Q)\sqrt{e_n} , \]
where $e_n=\deg_2(F^n)$.
\end{maintheorem}

The set $\mathcal K_Q$ depends only on $F,Q$, and $b_R$
only on $F,R$. The scalar limit $b_R$ also follows from the
spectral projection of Dang and Favre
\cite[Theorem~5.5 and Corollary~5.7]{DF} by testing the
pullback of the resolved hyperplane class of $R$ on a general
line. On surfaces one can use the earlier result of Boucksom,
Favre and Jonsson \cite[Corollary~3.6]{BFJ}. Here
$e_n=\lambda_2^n$, so the Hausdorff error is bounded for
birational maps. We obtain both limits by varying one map
at a time in Proposition~\ref{prop:shape}.

\begin{proof}
Write $\beta_n(R)=\deg(R\circ F^n)/D_n$. Apply
Proposition~\ref{prop:shape} with $G=F^n$. Taking $Q=F$ and
evaluating the support functions at $\mathbf1$ gives
\[ |\beta_{n+1}(R)-\beta_n(R)|\ll_F(\deg R)\sqrt{e_n}/D_{n+1} . \]
Taking $R=F$ instead, we have $\beta_n(F)=D_{n+1}/D_n$, so
for arbitrary $Q$,
\[ \left\|\frac{p_{F^{n+1}\circ Q}}{D_{n+1}}-\frac{p_{F^n\circ Q}}{D_n}\right\|_\infty \ll_F(\deg Q)\sqrt{e_n}/D_{n+1} . \]
Let $a_n=\sqrt{e_n}/\lambda^n$, with $e_0=1$.
Projective degrees are submultiplicative
\cite[Lemma~4.6]{RS}, so $D_n\ge\lambda^n$ and
$a_{n+j}\le a_na_j$. Since $\lim a_n^{1/n}=\sqrt{\lambda_2}/\lambda<1$,
\[ \sum_{k\ge n} a_k\le a_n\sum_{j\ge0} a_j\ll_F a_n . \]
Summing the two difference estimates gives limits $b_R$ and
$p_Q^\infty$ with respective errors $O_F((\deg R)a_n)$ and
$O_F((\deg Q)a_n)$.

In particular $D_{n+1}/D_n=b_F+O_F(a_n)$, with $b_F=\lambda$
by taking geometric means. Thus the successive differences
of $\log(D_n/\lambda^n)$ are $O_F(a_n)$. Summing once more
and exponentiating gives
\[ D_n=c_D\lambda^n+O_F(\sqrt{e_n}),\qquad c_D>0 . \]
For surfaces this is the Main Theorem of Boucksom, Favre
and Jonsson \cite{BFJ}. In arbitrary dimension the same
refinement of \eqref{eq:df} on projective space follows by
summation from Hu's estimate for the second differences of
$\log D_n$ \cite[Theorem~1.8]{Hu}.

The uniform limit $p_Q^\infty$ is a support function.
Its value at $\mathbf1$ is positive by the graph comparison
in Lemma~\ref{lem:degrees}. Indeed, on a common resolution let
$H,L,A$ be the hyperplane pullbacks for the identity, $Q$
and $F^n\circ Q$. Since $(\deg Q)H-L$ is effective, nefness
and the projection formula give
\[ (\deg_{\rm top}Q)D_n=L^{d-1}A\le(\deg Q)^{d-1}H^{d-1}A=(\deg Q)^{d-1}\deg(F^n\circ Q) . \]

Let $\mathcal K_Q$ have support function $c_Dp_Q^\infty$.
By Proposition~\ref{prop:shape},
\[ \|p_{R\circ F^n\circ Q}-\beta_n(R)p_{F^n\circ Q}\|_\infty\ll_d(\deg R)(\deg Q)\sqrt{e_n} . \]
We have $0\le\beta_n(R)\le\deg R$ and $\|p_Q^\infty\|_\infty\le\deg Q$
by submultiplicativity. Since $D_na_n\ll_F\sqrt{e_n}$, replacing
$\beta_n(R)p_{F^n\circ Q}$ by $b_R c_D\lambda^n p_Q^\infty$
changes the left side by at most the same order of magnitude.
\end{proof}

\step{Sharpness of the error}
Even when the degrees are exact powers, the Hausdorff error
can have order $\sqrt{e_n}$. For an integer $k\ge1$ take
\[ F(x,y)=(y^k,x^k+y^{2k}),\qquad R(x,y)=[x:y] . \]
Here $e_n=k^{2n}$ since a general point has $k^2$ preimages
under $F$. Let $\Delta=\{(u,v)\in\R_{\ge0}^2:2u+v\le1\}$.
For every $n\ge1$ we claim
\[ \mathcal N(F^n)=(2k)^n\Delta,\qquad \mathcal N(R\circ F^n)=(2k)^n\Delta\cap\{u+v\ge k^n\} . \]
Write $F^n=(A_n,B_n)$. Since $F^{-1}(0)=\{0\}$, the only
common zero of $A_n,B_n$ is the origin, so $[A_n:B_n]$
is reduced. The lowest homogeneous
parts are $x^{k^n},y^{k^n}$ in some order. With weights
$2,1$ on $x,y$, the weighted degrees of $A_n,B_n$ are
$(2k)^n/2,(2k)^n$, respectively, and the highest weight
part of $B_n$ contains both pure powers of that weight.
All these assertions follow by induction from
$A_{n+1}=B_n^k$ and $B_{n+1}=A_n^k+B_n^{2k}$.
The two weight bounds give the claimed inclusions. The pure
powers give all nonzero vertices, and the tuple $[1:A_n:B_n]$
also gives the origin.

Thus $\deg(R\circ F^n)=D_n=(2k)^n$, $b_R=1$ and
$\mathcal K_{\rm id}=\Delta$. The second polytope contains
both nonzero vertices of the first. By convexity of the
distance function, the Hausdorff distance is the distance
from the origin to the cut, exactly $k^n/\sqrt2=\sqrt{e_n/2}$.
After the birational substitution $Q(s,t)=(s,st)$, the same
cut appears as cancellation of the common factor $s^{k^n}$
in $[A_n\circ Q:B_n\circ Q]$.

\Needspace{11\baselineskip}
\subsection{The numerator and denominator}

Suppose $\lambda_{\rm u}<\lambda$ in Theorem~\ref{thm:one}.
Write $\lim_n\lambda^{-n}T^n=rH$, and let $K$ be the compact
convex set with support function $H$. We have $0\in K$ since
$H\ge0$, and $K$ is not a point. Set $u_i=H(-\varepsilon_i)$
and $u=(u_i)_i$. Clearing the monomial denominator of $F^n$
shows that $\mathcal K_{\rm id}=u+K$.

\begin{proposition}\label{prop:separate}
Uniformly on the unit sphere,
\[ T^n=\lambda^n rH+O_F(\sqrt{e_n}) . \]
For $f\in\C(x)^\times$ write $f_n=P_n/S_n$ with coprime
$P_n,S_n\in\C[x]$. Let $t=h_f(r)$ and $b_f=b_{[1:f]}$.
Then $b_f\ge|t|$. The Newton
polytopes of $P_n$ and $S_n$ are within Hausdorff distance
$O_F((\deg f)\sqrt{e_n})$ of the respective sets
\[ \lambda^n\big(b_f u+(b_f+\min(0,t))K\big),\qquad \lambda^n\big(b_f u+(b_f-\max(0,t))K\big) . \]
\end{proposition}

\begin{proof}
\step{Determining the translations}
First restrict $v$ to a small spherical ball about $r/\|r\|$.
There $H$ is bounded below by a positive constant since
$H(r)=1$. Thus $H\circ T=\lambda H$ gives
$\|T^nv\|\gg_F\lambda^n$. By the derivative estimate in the
proof of \eqref{eq:cap}, $\Lip(S^n)\ll_F e_n/\lambda^{2n}$
on this ball. The Lipschitz map $w\mapsto w-rH(w)$
vanishes at the fixed direction $r/\|r\|$. Evaluating it at
$S^n v$ and multiplying by $\|T^nv\|\ll_F\lambda^n$ gives
\[ T^nv-\lambda^n rH(v)=O_F(e_n/\lambda^n)=O_F(\sqrt{e_n}) . \]

For the pairs $[1:x_i]$ and $[x_i:\sigma^k x_j]$ of
\eqref{eq:pencil}, Theorem~\ref{thm:shape} and
$\mathcal K_{\rm id}=u+K$ give a linear form $\ell'_n$ with
\[ p\circ T^n=b_R\lambda^n H+\ell'_n+O_F(\sqrt{e_n}) . \]
Dividing by $\lambda^n$ shows that $(p(r)-b_R)H$ is a limit
of linear forms. Since $H$ is nonlinear, $b_R=p(r)$. On the
ball the estimate just proved now bounds $\ell'_n$ by
$O_F(\sqrt{e_n})$. The same bound holds on the whole sphere
since the ball contains a basis. Hence
\begin{equation}\label{eq:anchored}
 p(T^n v)=\lambda^n p(r)H(v)+O_F(\sqrt{e_n})\qquad(\|v\|=1).
\end{equation}

\step{Recovering negative coordinates}
Fix a unit vector $v$ and write $a=T^n v$, $b=T^{n+k}v$,
$L=\lambda^n H(v)$. For these two families of pencils,
\eqref{eq:anchored} gives, with $E=C_F\sqrt{e_n}$,
\[ |(a_i)_+-Lr_i|\le E,\qquad |\max(a_i,b_j)-L\max(r_i,\lambda^k r_j)|\le E . \]
If every $a_i\ge-E$, the first inequality gives
$|a_i-Lr_i|\le2E$. Otherwise choose $a_i<-E$. Then $Lr_i\le E$
and $\max(a_i,b_j)\ge-E$ forces the maximum to be $b_j$ for
every $j$. Hence $|b_j-\lambda^k Lr_j|\le E+Lr_i\le2E$.
The Lipschitz inverse $T^{-k}=T_{F^{-k}}$ sends
$\lambda^k Lr$ to $Lr$, so again $a=Lr+O_F(E)$.

Finally $h_{f_n}=h_f\circ T^n$ and $\Lip(h_f)\ll_d\deg f$.
For $p_n=p_{[1:f_n]}$ we have
\[ h_{P_n}=p_n+\min(0,h_{f_n}),\qquad h_{S_n}=p_n-\max(0,h_{f_n}) . \]
Indeed $p_n$ is the maximum of the two support functions and
$h_{f_n}$ is their difference. Apply Theorem~\ref{thm:shape}
to $p_n$ and the weight estimate to $h_{f_n}$. After division
by $\lambda^n$ both limits are sublinear. Since $K$ has
positive width in some direction, the coefficients of $H$
must be nonnegative. This gives $b_f\ge|t|$ and
proves the two estimates.
\end{proof}

\subsection{The ratio of measure to degree}
\begin{corollary}\label{cor:ratio}
Assume $\lambda_{\rm u}<\lambda$ in Theorem~\ref{thm:one}
and fix a birational chart $Q$ over $\C$. Let $f\in\C(x)^\times$
and $t=h_f(r)$. Then
\[ \deg f_n=b_f D_n+O_F\big((\deg f)\sqrt{e_n}\big) . \]
If $b_f>0$, for
$\sqrt{\lambda_2}<\eta<\lambda$ we have
\[ \frac{m(f_n\circ Q)}{\deg f_n}=\frac{c_Q}{c_D}\frac{t}{b_f}+O_{f,Q,\eta}\big((\eta/\lambda)^n\big) . \]
The denominator is the degree in the original variables.
If we take the degree in the $Q$ chart as well, replace $c_D$
by $c_{D,Q}=\lim_n\lambda^{-n}\deg(F^n\circ Q)>0$.

We have $b_f=t$ whenever $f_n\circ Q$ is Laurent at infinitely
many times, in particular for $f\in A$ in the original chart.
If $\lambda_2<\lambda$, then $b_f>0$ for every nonconstant
rational $f$.
\end{corollary}

\begin{proof}
For $R=[1:f]$ the proof of Theorem~\ref{thm:shape} gives
$\beta_n(R)=b_f+O_F((\deg f)a_n)$. Multiplication by $D_n$
gives the degree estimate.
Thus $\deg f_n=b_fc_D\lambda^n+O_{F,f}(\sqrt{e_n})$. For
$b_f>0$ divide the integrated expansion in
Theorem~\ref{thm:one} by this estimate, using $\sqrt{e_n}\ll_{F,\eta}\eta^n$.
For the degree in the $Q$ chart, evaluate the support functions
in Theorem~\ref{thm:shape} at $\mathbf1$. This gives the same
formula with $c_{D,Q}=h_{\mathcal K_Q}(\mathbf1)>0$, since
$\mathcal K_Q$ lies in the nonnegative orthant and is nonzero.
If $b_f=0$ and $f$ is nonconstant, Lemma~\ref{lem:degrees}
gives $1\le\lambda_f\le\lambda_2/\lambda$.

\step{Laurent iterates in a fixed chart}
At the indicated times the poles of $f_n$ in the original
complex torus lie among the finitely many divisors omitted by
an isomorphism of open sets for $Q$. Their orders are bounded
independently of $n$. To see this, fix such a divisor $D$.

The restriction of $\nu_D$ to $\Q(x)$ is either trivial or
a positive multiple of the order of a nonboundary prime
$\mathfrak p$ of $A$. Indeed, if a rational Laurent polynomial
vanishes on $D$, then $D$ lies over a unique irreducible factor
over $\Q$, and we may localize to $\Q[x^{\pm1}]$.
In the nontrivial case
$\nu_D(\sigma^n x_i)=c\,\nu_{\sigma^{-n}\mathfrak p}(x_i)$
for some $c>0$. For an infinite orbit all these orders
vanish for large $n$, since the boundary is finite. For a
periodic orbit of period $k$ they vanish at every multiple
of $k$. In the trivial case they vanish for all $n$.

Whenever the orders vanish, $F^n$ is an isomorphism near
the generic point of $D$ onto an open set of the torus,
since both $F^n$ and $F^{-n}$ are Laurent. Thus the pole
order of $f_n$ there is bounded by the pole orders of $f$.
In the periodic case apply this argument to $F^{jk}$ and
the finitely many functions $f_0,\ldots,f_{k-1}$.

Consequently the reduced denominators on the Laurent
subsequence belong to a finite list up to monomials and
scalars. Their limiting support function after normalization
is linear. By Proposition~\ref{prop:separate} this forces
$b_f=\max(0,t)$ since $H$ is nonlinear. Together with
$b_f\ge|t|$ this gives $b_f=t$.
\end{proof}

Every rational number in $[-1,1]$ occurs as $t/b_f$.
Choose $r_i=1$ and let $f$ be the quotient of coprime
polynomials in $x_i$ of degrees $p,q$ with $\max(p,q)>0$.
Then $t=p-q$ and $b_f=\max(p,q)$ by multiplicativity of
degree under postcomposition with a map of $\PP^1$.

Consider a two-sided mutation loop in a Laurent phenomenon
algebra over $\Z$ as in the introduction. Each mutation has
logarithmic Jacobian $-1$. Take any cluster as the initial
variables and the upper algebra as $A$. If $\lambda_2<\lambda$,
Corollary~\ref{cor:ratio} with $Q=\mathrm{id}$ gives the same
strictly positive limiting ratio for all cluster variables,
including those from different clusters.

\subsection{The error on a surface}

Suppose $d=2$ in Theorem~\ref{thm:one}. If
$\lambda_{\rm u}=\lambda$, the unit lattice has rank two
since $\lambda>1$. Thus a positive power of each coordinate
is a unit, so each coordinate is itself a unit. The map $F$
is signed monomial and preserves Haar measure on $\T^2$.
Hence $m(f_n)=m(f)$ for every $n$.

Assume henceforth that $\lambda_{\rm u}<\lambda$.
The inverse map satisfies the same hypotheses. Exchanging
the factors of the graph preserves the degree of a birational
surface map, and inversion
preserves the spectral radius of a lattice automorphism of
rank at most two. Write $s$ and $H^-$ for the analogues
of $r$ and $H$ for $F^{-1}$. Thus
\[ \lambda^{-n}T^{-n}\longrightarrow s H^-,\qquad H^-\circ T=\lambda^{-1}H^- . \]
Both $r$ and $s$ have irrational slope, since a unimodular
integral matrix cannot expand a primitive integral vector along
its own ray. As $r,s\ge0$, all their coordinates are positive.

\begin{lemma}\label{lem:backward}
The zero set of $H^-$ is $\R_{\ge0}r$. On the unit circle
we have $T^n=\lambda^n rH+O_F(\lambda^{-n})$.
\end{lemma}

\begin{proof}
The closed convex cone $C=\{H^-=0\}$ contains $r$ since
$Tr=\lambda r$. By Proposition~\ref{prop:separate} for $F^{-1}$,
the union $B$ of the images of $C\cap\{\|v\|\le1\}$ under
all $T^{-j}$, $j\ge0$, is bounded. By Lemma~\ref{lem:substitution}
for $F$ and $F^{-1}$, $T$ is an area-preserving homeomorphism.
Thus $T^{-1}B\subseteq B$ is equality up to a null set, since
$B$ has finite area. Almost every point of $B$ therefore stays
in $B$ under forward iteration. If $C$ had interior, a set
of positive area in $B$ near $r/\|r\|$ would satisfy $H>0$
and hence escape. Thus $C$ is a ray or a line. If $C$ were a
line, $T^{-1}$ would preserve both sides since it fixes the
direction of $s$ and $H^-(s)=1$. Yet every direction off $C$
converges to that of $s$ under backward iteration.

Near $r$ the map $T$ is a single matrix $M$ with eigenvalues
$\lambda$ and $\det(M)/\lambda$. Choose a small open arc
$U$ about $r/\|r\|$ whose closure maps strictly inside $U$
under $S$. Off $U$ on the unit circle, $H^-$ is bounded
below by a positive constant. Thus until the direction enters
$U$ we have $\|T^nv\|\ll_F\lambda^{-n}\|v\|$ by the identity
for $H^-$. This bound holds at entrance as well by one more
iteration. On the cone over $U$, $rH$ is the spectral
projection of $M$ for $\lambda$, so the complementary
component contracts by $\lambda^{-1}$ at each step. Since
$H\circ T=\lambda H$, this proves the estimate.
\end{proof}

In particular, if $f_n$ is Laurent, its Newton polygon is
within $O_F((\deg f)\lambda^{-n})$ of $\lambda^n tK$, where
$t=h_f(r)$. Indeed $h_{f_n}=h_f\circ T^n$ differs from
$\lambda^n tH$ by at most this amount on the unit circle.
If $t<0$, the support function of $\lambda^n tK$ is
$-\lambda^n tH(-v)$ at $v$. Its difference from
$\lambda^n tH(v)$ is $\lambda^n|t|(H(v)+H(-v))$, at most twice the error bound since $h_{f_n}(v)+h_{f_n}(-v)\ge0$.

For logarithms we also need to control small values.
Write $\log^-t=\max(0,-\log t)$ for $t>0$ and $\log^-0=+\infty$.

\begin{proposition}\label{prop:surface}
Let $Q$ be any fixed birational chart over $\C$. For every
nonzero polynomial $p\in\C[x]$ the random variables
\[ \log^+|p_n\circ Q|-\lambda^n h_p(r)G_Q \]
are bounded in absolute value by a common function with a
finite exponential moment. There is a continuous function
$G\ge0$ on $(\C^\times)^2$, independent of $p$, such that
on every compact subset $B_0$ of the complex torus
\begin{equation}\label{eq:positive}
 \log^+|p_n|=\lambda^n h_p(r)G+O_{F,p,B_0}(1) .
\end{equation}
We have $G_Q=G\circ Q$ almost everywhere. For every
$f\in\C(x)^\times$ and $1\le \ell<\infty$,
\[ \big\|\log|f_n\circ Q|-\lambda^n h_f(r)G_Q\big\|_{L^\ell}\ll_{F,f,Q} n+\ell . \]
The last bound improves to $O_{F,f,Q}(\ell)$ if, for each $n$,
each coordinate of $F^n\circ Q$ on $\T^2$ lies almost
everywhere on a fixed real line through zero in $\C$.
The lines may depend on the coordinate and on $n$.
\end{proposition}

For instance, $z\mapsto i(1-z)/(1+z)$ in each coordinate
sends the unit circles to the real axes. The iterates are real
there since $F$ is defined over $\Q$. In an arbitrary chart we obtain
\[ m(p_n\circ Q)=\lambda^n h_p(r)c_Q-\int_{\T^2}\log^-|p_n\circ Q|\,d\mu+O_{F,p,Q}(1) . \]
Thus for a polynomial the boundedness of the averaged error
is equivalent to a uniform bound on the last integral.

\begin{proof}
Write $L_j=\Log(F^j\circ Q)$ on the unit torus and
$q(v)=\max(0,v_1,v_2)$. It suffices to consider a nonconstant
polynomial $p$, since we can subtract logarithms for rational
functions. Shrink $U$ in Lemma~\ref{lem:backward} so that
$p$ and the coordinates of $F^{\pm1}$ each have a unique
leading monomial throughout its closure. Since $r$ has
irrational slope, $Tr=\lambda r$ and $T^{-1}r=\lambda^{-1}r$,
we can also arrange that $q(Tv)\ge(1+\epsilon)q(v)$ and
$q(T^{-1}v)\gg\|v\|$ there for some $\epsilon>0$.

\step{Before escape}
By Lemma~\ref{lem:backward} and uniform convergence to $sH^-$,
choose $k\ge1$ so that both coordinates of $T^{-k}v$ are at
least $3\|v\|$ for directions outside $U$. We claim that
for a sufficiently large $R$,
\begin{equation}\label{eq:backward}
 q(L_{j-k})\ge2\|L_j\|\quad\text{if }j\ge k,\quad
 q(L_j)>R,\quad L_j/\|L_j\|\notin U .
\end{equation}

To see why cancellation cannot affect this estimate, consider
a wall of $T^{-k}$ at a direction $v$ with $T^{-k}v>0$.
Write the adjacent matrices as $D$ and $D+a\ell$, where
$a$ is a nonzero column and the linear form $\ell$ vanishes
at $v$ and is positive on the second side. The coordinates of $T^{-k}$ are
convex, so $a\ge0$. Equality of the determinants implies
$\ell D^{-1}a=0$. In dimension two this gives $a=cDv$
with $c>0$. On the image the two matrices of $T^k$ are
$D^{-1}$ and $D^{-1}-cv\ell D^{-1}$, with $\ell D^{-1}$
positive on the second side. Convexity now gives $v\le0$.

Consequently, outside $U$ the gap between the two largest
monomial weights in each coordinate of $F^{-k}$ is at least
a positive constant times $q(v)$, unless that coordinate is
a monomial. Indeed the gap can vanish only where $q=0$,
and on a finite subdivision into sectors both functions are
linear, so it suffices to compare them on the bounding rays.
Thus for $q(L_j)>R$ outside $U$, the leading monomials give
$L_{j-k}=T^{-k}L_j+O_{F,p}(1)$, proving \eqref{eq:backward}.

\step{Escape along the expanding ray}
Let $N$ be the first $j\ge0$ with $q(L_j)>R$ and
$L_j/\|L_j\|\in U$, or $\infty$ if there is none. Set
$B=1+R+\max_{0\le j<k}q(L_j)$. This has a finite
exponential moment by Lemma~\ref{lem:substitution} applied
to the identity and the finitely many coordinate functions.
Induction using \eqref{eq:backward} gives $q(L_j)\le B$
for $j<N$. At a finite entrance time we have
$\|L_N\|\ll B$. This follows from $\|v\|\ll q(v)$ in $U$
if $N=0$. For $N>0$ the leading monomials of
$F^{-1}$ give $L_{N-1}=T^{-1}L_N+O_F(1)$, whence
$\|L_N\|\ll1+q(L_{N-1})$.

As $S$ sends the closure of $U$ into $U$, for large $R$
the recurrence $L_{j+1}=ML_j+O_F(1)$ keeps the direction
in $U$ and increases $q(L_j)$ for all
$j\ge N$. The component in the contracting eigenspace is
$O(B)$. In the expanding eigenspace, summing the bounded
errors after division by $\lambda^{j+1}$ gives
\[ L_j=\lambda^j rG_Q+O(B)\qquad(j\ge N), \]
since Theorem~\ref{thm:one} identifies the limit. Hence
$\lambda^j G_Q\ll B$ before entrance as well. If $N=\infty$,
the bound on $q(L_j)$ gives $G_Q=0$. The leading monomial
of $p$ after entrance and the upper bound
$\log^+|p_j\circ Q|\ll_p 1+q(L_j)$ beforehand prove the
first assertion. In fact after entrance we have
$\log|p_j\circ Q|=\lambda^j h_p(r)G_Q+O_p(B)$.

In the original variables $q(\Log F^j)$ extends continuously
across coordinate zeros as the maximum of the two positive
logarithms. Thus $B$ is bounded on each compact polyannulus.
For $r_i=1$ set $g_n=\lambda^{-n}\log^+|(F^n)_i|$.
Apply the preceding bounds with $Q(z)=e^u z$ on each torus
of fixed radii in the polyannulus. Almost everywhere on that
torus we have $|g_m-g_n|\ll\lambda^{-m}+\lambda^{-n}$ with
a constant independent of $u$. Continuity extends this bound
to the whole polyannulus. The uniform limit $G$ satisfies
\eqref{eq:positive} by the same argument. Taking this
coordinate after substitution gives $G_Q=G\circ Q$ almost
everywhere. On $\{G>0\}$ the limit is pluriharmonic, since
on each compact subset the coordinate moduli eventually
exceed one.

\step{Small values}
For a fixed Laurent polynomial $g\ne0$ set
$\Delta_g(w)=|\log|g(w)|-h_g(\Log w)|$. Denote by $E_j$
the sum of $\Delta_g(F^j\circ Q)$ for $g=p$ and the two
coordinates of $F^{-k}$. If $k\le j<N$ and $L_j$ points
outside $U$, then $3\|L_j\|\le q(L_{j-k})+E_j$ by the
choice of $k$. Inside $U$ before entrance
we have $\|L_j\|\ll R$. To include the first $k$ terms let
$B'=B+\sum_{i=0}^{k-1}\|L_i\|$. Then
\[ \|L_j\|\ll B'+E_j,\qquad |\log|p_j\circ Q||\ll_p B'+E_j\qquad(j<N) . \]
For $1\le \ell<\infty$ we have $\|B'\|_{L^\ell}\ll \ell$ and
$\|E_j\|_{L^\ell}\ll j+\ell$ by \eqref{eq:sub} and the argument
after \eqref{eq:defect}. Together with the estimate after
entrance this proves the general moment bound.

\step{Integration on real lines}
Suppose that the coordinate values lie on the stated lines. On each product of two half-lines use logarithmic
area $dv_1\,dv_2$, where $v=\Log w$. The absolute Jacobian
of the map from angles to $v=L_j$ equals $|\det J_Q|$,
since the phases are locally constant and $\det J_F=\pm1$.
Birationality gives injectivity off a null set when the
half-lines are specified. Thus the image of Haar measure
has density bounded in $L^{1+\epsilon}$ uniformly in $j$
for some $\epsilon>0$. Indeed the integral of its
$(1+\epsilon)$-th power over all four products of half-lines
is a constant times $\int_{\T^2}|\det J_Q|^{-\epsilon}\,d\mu$,
finite for small $\epsilon$ by Lemma~\ref{lem:substitution}
applied to the identity.

On every unit square in the $v$-plane the area where
$\Delta_g>t$ is $O_g(e^{-c_g t})$ for some $c_g>0$, uniformly
in the square and the phases. To see this, apply the cofactor
argument after \eqref{eq:defect} to the substitution
\[ w_\ell=b_\ell(1-z_\ell)/(1+z_\ell),\qquad b_\ell\in\C^\times,\quad \ell=1,2 . \]
It gives $\|\Delta_g(w)\|_*\ll_g1$ uniformly in the scalars
$b_\ell$ since the degree bounds and the logarithmic Jacobian
are independent of them. Choose the scalars so that the desired
half-lines occur and $\Log b$ is the lower left corner of the
square. For $z_\ell=e^{i\theta_\ell}$ we have
$w_\ell/b_\ell=-i\tan(\theta_\ell/2)$. On either half-line,
the image of Haar measure under $s=\log|w_\ell/b_\ell|$
has density $1/(2\pi\cosh s)$, bounded below on $[0,1]$.
This proves the area bound.

Fix $\alpha>0$. Summing over the unit squares and applying
H\"older's inequality gives a uniform exponential tail for
$(E_j-\alpha\|L_j\|)_+$. Indeed, in a square at distance $l$
from the origin, a value above $t$ requires one of the three
deviations to exceed $(t+\alpha l)/3$. The resulting area
bounds sum to $O_\alpha(e^{-ct})$ for some $c>0$. Taking
$\alpha$ small, we can absorb $\alpha\|L_j\|$ in the preceding
bound for $\|L_j\|$ when $j<N$. This gives the uniform estimate
before entrance and completes the proof.
\end{proof}

There is also a bound for arbitrary $Q$ if we average the
initial logarithmic radii $u$ over a bounded box of positive
volume. Replace $Q(z)$ by $Q(e^u z)$ and use the corresponding
limit $G_{Q,u}$. With respect to logarithmic volume $du\,d\mu$,
the real Jacobian of $F^j\circ Q$ has absolute value
$|\det J_Q|^2$. The same density argument and integration
over the phases give a uniform exponential moment for the
error on the box times $\T^2$. By Jensen's inequality the
angular $L^1$ norm has a uniform exponential moment in $u$.
Thus it is $O_{f,Q,u}(\log(n+2))$ for almost every $u$ by
Borel--Cantelli.

\subsection{The original unit torus}

Consider the single-ray surface case of Theorem~\ref{thm:one}.
Write $J$ for the boundary of $\{G=0\}$ in $(\C^\times)^2$
and $\delta(z)=\min(1,\operatorname{dist}(z,J))$, using Euclidean
distance. To estimate the negative part of $\log|p_n|$ near
$J$ we compare the maxima of $G$ on concentric bidisks.

For $z\in\T^2$ write $ze^{i\zeta}=(z_j e^{i\zeta_j})_{j=1,2}$.
Let $U_z(s)$ be the maximum of $G(ze^{i\zeta})$ on the complex
bidisk $\|\zeta\|_\infty\le s$. With $s_0=1/100$ define
\[ L(z)=\sup_{\substack{0<s<t\le s_0\\ U_z(s)>0}}\frac{\log U_z(t)-\log U_z(s)}{\log(t/s)},\qquad \Psi(z)=\min\{\log(1/\delta(z)),L(z)\} . \]
An empty supremum is zero and $\log(1/\delta)=+\infty$ on $J$.
By continuity we may take the supremum over rational radii,
so $L$ is measurable.

\begin{proposition}\label{prop:boundary}
For every $f\in\C(x)^\times$ there exists $A_f>0$ such that
\[ \big\|\log|f_n|-\lambda^n h_f(r)G\big\|_{L^1(\T^2)} \ll_{F,f} 1+\int_{\{\lambda^nG<A_f\}}\min\{n,\Psi(z)\}\,d\mu(z) . \]
In particular, the averaged error is bounded if $\Psi$ is
integrable or if $\mu\{G<s\}=O(1/\log(1/s))$ as $s\downarrow0$.
It is $o(n)$ if $\Psi$ is finite almost everywhere, in
particular if $\mu(J\cap\T^2)=0$.
\end{proposition}

For example, $\Psi$ is integrable if
$\mu\{\delta<s\}\ll s^\alpha$ for some $\alpha>0$.
It is bounded if $U_z(4s)\le D U_z(s)$ uniformly for
$s\le s_0$ with $U_z(s)>0$. Indeed, $G$ is plurisubharmonic
by \eqref{eq:positive} for a coordinate. The maximum principle
on complex lines gives convexity of $U_z(s)$ in $\log s$.
Its right derivative with respect to $\log s$ is at most
$(U_z(4s)-U_z(s))/\log4$, so $L(z)\le(D-1)/\log4$.

\begin{proof}
By \eqref{eq:positive} it suffices to estimate $u_n=\log^-|p_n|$
for a nonconstant polynomial $p$. Set $t=h_p(r)>0$. On a
closed polyannulus $V_0$ containing all the bidisks of radius
$4s_0$ centered on $\T^2$ we have
\[ |\log^+|p_n|-\lambda^ntG|\le C,\qquad \sup_n\int_{V_0}|p_n|^{-\epsilon}\,dV<\infty \]
for some $C,\epsilon>0$, with $dV$ Lebesgue measure.
The second estimate follows from the volume bound after
Proposition~\ref{prop:surface}, since
$u_n\le|\log|p_n|-\lambda^ntG|$ and logarithmic volume
is comparable to $dV$ on $V_0$.

\step{From a complex point to a real square}
If $h$ is holomorphic and $|h|\le1$ on the disk of radius $4$
about zero, then
\[ \int_{-1}^1\log^-|h(x)|\,dx\ll\log^-|h(a)|\qquad(|a|\le1) . \]
We may suppose $h(a)\ne0$. Apply Poisson--Jensen on a circle
of radius between $3$ and $4$ avoiding the zeros. Harnack's
inequality handles the nonnegative harmonic term and the
Green functions with poles outside the disk of radius $2$.
The remaining Green functions have uniformly bounded integrals
on the interval and a uniform positive lower bound at $a$.
Applying the estimate in each variable gives
\[ \int_{[-1,1]^2}\log^-|h(x,y)|\,dx\,dy \ll \int_{-1}^1\log^-|h(a_1,y)|\,dy \ll \log^-|h(a_1,a_2)| \]
under the corresponding assumptions on the bidisk.

For $z\in\T^2$ let $I_z(q)$ be the real angular square of
half side $q$ centered at $z$. Write $V(q)$ for the logarithm
of the maximum of $|p_n(ze^{i\zeta})|$ on the complex bidisk
$\|\zeta\|_\infty\le q$. We obtain, for $0<q\le s_0$,
\begin{equation}\label{eq:square}
 0\le\frac{1}{\mu(I_z(q))}\int_{I_z(q)}u_n\,d\mu-(-V(q))_+
 \ll V(4q)-V(q) .
\end{equation}
Indeed, on $I_z(q)$ the difference $u_n-(-V(q))_+$ lies
between zero and $V(4q)-\log|p_n|$. Apply the bidisk
estimate to $h(\zeta)=e^{-V(4q)}p_n(ze^{iq\zeta})$, taking
$a$ at a maximum of $|h|$ on the unit bidisk.

\step{Choosing the radius}
Fix $A$ with $tA>C+1$. Let $s=s_n(z)$ be the distance in
complex angular coordinates, with the maximum norm, to
$\{\lambda^nG\ge A\}$, capped at $s_0$. Then $s_n$ is
$1$-Lipschitz in the angles, $s_n(z)>0$ exactly when
$\lambda^nG(z)<A$, and $u_n$ vanishes where $s_n=0$.
For $s>0$ we claim that the mean of $u_n$ on $I_z(s/8)$
is $O(1+\Psi(z))$.

By continuity $\lambda^n U_z(s)\le A$, with equality if $s<s_0$.
Hence $V(s)\le tA+C$. The image of the bidisk of radius $s/8$
in $V_0$ has volume comparable to $s^4$, so the inverse moment
bound gives $e^{V(s/8)}\gg s^{4/\epsilon}$. By \eqref{eq:square}
the mean is $O(1+\log(1/s))$. This proves the claim for
$s\ge s_0/e$.

Suppose $s<s_0/e$. Then $V(s)\ge0$ by \eqref{eq:positive}
at a maximizing point for $U_z(s)$. If $\delta(z)>100s$, the
bidisk of radius $8s$ misses $J$. Since it contains a point
where $G>0$, the function $G$ is positive and pluriharmonic
throughout the bidisk. Harnack's inequality gives
$\lambda^n U_z(4s)\ll A$, so $V(4s)$ is bounded above.
Thus \eqref{eq:square} at $q=s$ bounds the mean on $I_z(s)$
and hence on $I_z(s/8)$ by a constant. If $\delta(z)\le100s$,
our first bound is $O(1+\log(1/\delta(z)))$.

It remains to obtain a bound of order $1+L(z)$ when $L(z)$
is finite. Take $R=s\exp(1/(1+L(z)))$, so $R\le s_0$ and
$\lambda^n U_z(R)\le eA$. Hadamard's three-circles theorem
on complex lines gives convexity of $V(q)$ in $\log q$.
Since $V(s)\ge0$ and $V(R)\le C+teA$,
\[ V(s/8)\ge V(s)-\frac{\log8}{\log(R/s)}(V(R)-V(s))\ge -(C+teA)(1+L(z))\log8 . \]
Applying \eqref{eq:square} at $q=s/8$ proves the claim.

\step{Integration over the centers}
For $n\ge1$ we have $\|u_n\|_{L^n}\le C_1 n$ by
Proposition~\ref{prop:surface}. Thus
$\int(u_n-2C_1n)_+\,d\mu\le 2C_1n\,2^{-n}$.
The mean of $\min(u_n,2C_1n)$ on $I_z(s/8)$ is
$O(1+\min(n,\Psi(z)))$. Integrating these means over
$s_n(z)>0$ bounds the integral of the truncated function up
to a constant. Indeed, for $s_n(w)>0$ every center $z$ in
$I_w(s_n(w)/16)$ satisfies $w\in I_z(s_n(z)/8)$ and
$s_n(z)\asymp s_n(w)$ by the Lipschitz bound. The measure
of these centers is comparable to $s_n(w)^2$, canceling
the normalization of the means. Fubini therefore gives
\[ \int u_n\,d\mu\ll n2^{-n}+\int_{\{\lambda^nG<A\}}(1+\min\{n,\Psi(z)\})\,d\mu(z) . \]
For $f$ take the larger threshold for its numerator and
denominator, ignoring constant factors. The sublevel bound
in the statement gives a set of measure $O(1/n)$. For the
last assertion divide by $n$ and apply dominated convergence.
\end{proof}

\step{The constant term on escaping orbits}
Suppose $G>0$ almost everywhere on $\T^2$ and
$\Psi\in L^1(\T^2)$. Then $\int u_n\,d\mu\to0$ for each
nonconstant polynomial by dominated convergence in the
preceding estimate. The same conclusion holds if
$\mu\{G<s\}=o(1/\log(1/s))$ as $s\downarrow0$, without any
assumption on $\Psi$.

For a rational function $f\ne0$ write $a_f x^{m_f}$ for the
quotient of the leading terms of its numerator and
denominator in direction $r$. These terms are unique
since the slope of $r$ is irrational. Let $a=(a_{F_1},a_{F_2})$
and $b=(I-M)^{-1}\Log a$, where $M$ is the matrix of $T$ near
$r$. Under either hypothesis we have
\[ \log|f_n|-\lambda^n h_f(r)G\longrightarrow \log|a_f|+\langle m_f,b\rangle\qquad\text{in }L^1(\T^2) . \]
In particular
\[ m(f_n)=c_{\rm id}h_f(r)\lambda^n+\log|a_f|+\langle m_f,b\rangle+o(1) . \]

Indeed, $G>0$ almost everywhere in either case. On almost
every orbit both components of $L_n=\Log F^n$ are eventually
positive by \eqref{eq:positive}, since $r_1,r_2>0$. Thus
$W_n=L_n-\lambda^n rG-b$ is bounded and the leading monomials
give $W_{n+1}=MW_n+o(1)$. The contracting component tends
to zero by forward iteration. For the expanding component,
write $w_{n+1}=\lambda w_n+\epsilon_n$ with $\epsilon_n\to0$.
Boundedness gives $w_n=-\sum_{j\ge0}\lambda^{-j-1}\epsilon_{n+j}\to0$.
For a nonconstant polynomial $p$ the error in \eqref{eq:positive}
therefore tends to $\log|a_p|+\langle m_p,b\rangle$ almost
everywhere. Dominated convergence and the estimate for
$\log^-|p_n|$ give the $L^1$ limit for polynomials. Subtracting
gives the result for $f$.

\subsection{Expansion before escape}

Along an escaping orbit we can bound $\Psi$ from above
by controlling the inverse derivatives. On the boundary
$J$ the same calculation gives a necessary condition for
$\Psi$ to be finite.

For $z\in\T^2$ write $z_j=F^j(z)=(z_{j,1},z_{j,2})$ and
let $A_j=D(F^j)(z)$ denote the ordinary complex derivative.
On a fixed compact polyannulus containing the angular bidisks
of radius $4s_0$, choose $C>0$ such that
\[ \big|\log^+\|F^j(w)\|_\infty-\lambda^jG(w)\big|\le C \]
for all $j$, by \eqref{eq:positive} and $\max_i r_i=1$.
Fix $R>e^{C+1}$ and let $N=N(z)$ be the first $j$ with
$\|z_j\|_\infty>R$, or $\infty$ if there is none. Then
$N<\infty$ exactly when $G(z)>0$. We omit the null set
on which some coordinate vanishes along the orbit. For
$1\le n\le N$ finite, write $B_n=2+\max_{0\le i<n}\|A_i^{-1}\|$.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:derivatives}
In the single-ray surface case of Theorem~\ref{thm:one} the
following assertions hold.
\begin{enumerate}
\item If $N<\infty$, then
\[ \Psi(z)\le\log(1/\delta(z))\ll_{F,R}\log(NB_N) . \]
\item If $z\in J\cap\T^2$ and $\Psi(z)<\infty$, then
\[ \liminf_{n\to\infty}\frac{\log B_n}{n}\gg_{F,R}\frac{1}{1+\Psi(z)} . \]
\item Suppose all $z_i$ with $i<N(z)$ lie in a fixed compact
subset of $(\C^\times)^2$. Suppose also that there are
$c>0$ and $\theta>1$ such that for almost every $z$ some
unit vector $v=v(z)\in\C^2$ satisfies
\[ \|A_jv\|\ge c\theta^{j-i}\|A_iv\|\qquad(0\le i\le j<N(z)) . \]
Then $U_z(4s)\ll U_z(s)$ and $U_z(s)\gg s^{\log\lambda/\log\theta}$
uniformly for $z\in\T^2$ and $0<s\le s_0$. In particular
$L$ and $\Psi$ are bounded.
\end{enumerate}
\end{proposition}

By (1), $\Psi$ is integrable if $N$ is finite almost everywhere
and both $\log N$ and $\log B_N$ are integrable. For instance,
this holds if $\mu\{N>n\}\ll n^{-\alpha}$ for some $\alpha>0$
and $B_N\ll N^\beta$ for some $\beta>0$. By (2), integrability
of $\Psi$ requires at least exponential growth of $B_n$ almost
everywhere on $J\cap\T^2$. Part (3) gives a sufficient condition
in terms of expansion in one direction.

\begin{proof}
For a nearby initial point $w$ write $\Delta_i=F^i(w)-z_i$.
Setting $E_i=\Delta_{i+1}-DF(z_i)\Delta_i$ and iterating gives
\begin{equation}\label{eq:variation}
 \Delta_j=A_j\Delta_0+\sum_{0\le i<j} A_j A_{i+1}^{-1}E_i .
\end{equation}

\step{Control up to a fixed time}
Fix a finite $n$ with $1\le n\le N$ and write $B=B_n$.
For $i<n$ the logarithmic Jacobian gives
$B^{-2}\le|\det A_i|=|z_{i,1}z_{i,2}|\le R^2$.
Each coordinate therefore has modulus at least $R^{-1}B^{-2}$.
Since $F$ is Laurent, its first two derivatives are bounded
by a fixed power of $B$ on balls of radius $(2RB^2)^{-1}$
about these points. Also $\|A_i\|=|\det A_i|\|A_i^{-1}\|$
in dimension two. Choose $H=B^b$ with $b$ large enough
in terms of $F,R$ that $H^{-1}\le(2RB^2)^{-1}$ and the
$H^{-1}$-neighborhood of $\T^2$ lies in the chosen polyannulus.
Increasing $b$ if necessary gives, for $1\le j\le n$,
\[ \|\Delta_j\|\le H\big(\|\Delta_0\|+\sum_{0\le i<j}\|\Delta_i\|^2\big)\qquad\text{if }\max_{i<j}\|\Delta_i\|\le H^{-1} . \]
Indeed, apply Taylor's inequality in \eqref{eq:variation},
using $A_n=DF(z_{n-1})A_{n-1}$ and $A_nA_n^{-1}=I$
at the last step. If $\|\Delta_0\|\le1/(8nH^2)$, induction
gives $\|\Delta_j\|\le2H\|\Delta_0\|$ through time $n$.

For $n=N<\infty$ we obtain $\|F^N(w)\|_\infty>e^C$ and
hence $G(w)>0$. Thus $\delta(z)\gg(NH^2)^{-1}$, proving (1).

For $z\in J$ we have $N=\infty$. Taking
$q_n=c_0/(nB_n^{2b})$ with $c_0>0$ sufficiently small
places the angular bidisk of radius $q_n$ inside the ball
just considered. On this bidisk $\|F^n(w)\|_\infty\le R+1$,
so $0<U_z(q_n)\ll\lambda^{-n}$, where positivity follows
from $z\in J$. Since $L(z)=\Psi(z)$, comparison with the
fixed radius $s_0$ gives
\[ n\log\lambda+\log U_z(s_0)\le\Psi(z)\log(s_0/q_n)+O_{F,R}(1) . \]
Since $\log(s_0/q_n)=2b\log B_n+\log n+O(1)$, division by
$n$ and passage to the lower limit give (2).

\step{Expansion in one direction}
Set $a_i=\|A_iv\|$ for $i<N$. We claim that
$\|A_jA_i^{-1}\|\ll a_j/a_i$ for $i\le j<N$.
Choose unitary bases with first vector $A_iv/a_i$ at time $i$.
In these bases the one-step derivative matrices are upper
triangular with uniformly bounded entries. From $i$ to $j$ the first diagonal entry is $a_j/a_i$
and the second has modulus $O(a_i/a_j)$, since the determinants
of all such products are bounded on the compact set.
The upper right entry is bounded by a constant times
\[ \sum_{i\le h<j}\frac{a_j}{a_{h+1}}\frac{a_i}{a_h}\ll\frac{a_j}{a_i} \]
by the assumed expansion. This proves the claim.

Fix a small $\epsilon>0$. For $0<s\le\min(s_0,\epsilon)$
let $n$ be the last index $j<N$ with $s a_j\le\epsilon$.
Such an index exists since $a_0=1$ and $a_j\ge c\theta^j$.
For $w=ze^{i\zeta}$ with $\|\zeta\|_\infty\le4s$
we have $\|\Delta_j\|\ll s a_j$ through time $n$. Indeed, if
$\|\Delta_i\|\le K s a_i$ for $i<j$, the sum in \eqref{eq:variation}
is bounded by a constant times
\[ K^2s^2 a_j\sum_{0\le i<j}a_i^2/a_{i+1}\ll K^2s^2a_j^2 , \]
since $E_i=O(\|\Delta_i\|^2)$ near the compact set.
Also $\|A_j\Delta_0\|\ll s a_j$ by the claim with $i=0$.
As $s a_j\le\epsilon/c$ for $j\le n$, we can first choose
$K$ large and then $\epsilon$ small to prove the bound by
induction. Hence $U_z(4s)\ll\lambda^{-n}$.

For the reverse bound fix a large integer $m$. If $N\le n+m$,
then $U_z(s)\ge G(z)>\lambda^{-N}$. Otherwise
$s a_{n+m}\ge c\theta^{m-1}s a_{n+1}>c\theta^{m-1}\epsilon$.
If $\lambda^{n+m}U_z(s)\le1$, then
$\|F^{n+m}\|_\infty\le e^{C+1}$ throughout the angular bidisk
of radius $s$. Since the angular chart has unitary
derivative at zero, Cauchy's estimate gives
$s a_{n+m}\ll e^{C+1}$, impossible for $m$ sufficiently large.
Thus $U_z(s)\gg\lambda^{-n}$ in either case.

This proves doubling for all sufficiently small $s$. Since
$cs\theta^n\le s a_n\le\epsilon$, we also obtain the stated
power lower bound. Both estimates extend to all centers by
continuity and to $s\le s_0$ by monotonicity and compactness.
\end{proof}

\section{Sharpness and error estimates}

\subsection{Two exponential rates and the transition at \texorpdfstring{$b=2$}{b=2}}

Take integers $a>b\ge2$ and write $d=a-b$. Consider
\[ F(x,y)=\big(y,P(y)/x\big),\qquad P(t)=t^b(1+t^d),\qquad F^n(x,y)=(t_n,t_{n+1}) . \]
Here $t_0=x$ and $t_1=y$. The logarithmic Jacobian is one.
All iterates in both directions are integral Laurent polynomials.
Indeed, for $C_j=t_j/t_{j-1}$ we have
$C_{j+1}=t_j^{b-2}C_j(1+t_j^d)$ and $t_{j+1}=C_{j+1}t_j$.
Reversal gives the other direction.
Let $\lambda>1$ and $\rho\ge1$ be determined by
$\lambda+\lambda^{-1}=a$ and $\rho+\rho^{-1}=b$. Thus
$\rho=1$ when $b=2$.

On the unit torus write $u_j=\log|t_j|$ and
$u_j^\pm=\max(0,\pm u_j)$. In taking logarithms we omit
the null set of orbits hitting zero.

\begin{proposition}\label{prop:tworates}
The projective degree is
$D_n=(\lambda^{n+1}-\lambda^{-n-1})/(\lambda-\lambda^{-1})$.
If $b\ge3$, then $|t_n|\to0$ or $|t_n|\to\infty$ for almost
every initial pair on $\T^2$, and there are $c_+,c_->0$ and
$0<\tau<1$ such that
\[ m(t_n)=c_+\lambda^n-c_-\rho^n+O(\tau^n),\qquad m(1+1/t_n)=c_-\rho^n+O(\tau^n) . \]
If $b=2$, then $c=\lim_n\lambda^{-n}m(t_n)>0$ and for
some $\delta>0$ we have $m(t_n)\le c\lambda^n-\delta n+O(1)$.
\end{proposition}

\begin{proof}
The weight map sends $(X,Y)$ to $(Y,\max(aY,bY)-X)$.
Let $q_0=0$, $q_1=1$ and $q_{j+1}=aq_j-q_{j-1}$. The orbits
of $(1,1)$ and $(-1,0)$ follow the branch with coefficient $a$.
Their second coordinates at time $n$ are $q_{n+1}-q_n$ and
$q_n$, respectively, and dominate their first coordinates.
The orbit of $(0,-1)$ stays nonpositive. Hence the least
common monomial denominator is $x^{q_n}$, and
$D_n=q_n+(q_{n+1}-q_n)=q_{n+1}$.

The map $F$ is birational, so $\lambda_2=1$. The ray through
$(1,\lambda)$ is fixed. By Theorem~\ref{thm:rays} there is at
most one other periodic ray of rate greater than one, so it
too must be fixed. Solving the eigenvalue equation on the two
half-planes gives a second such ray, through $(-1,-\rho)$,
precisely when $b\ge3$. Write $G_\pm$ for the functions of
Theorem~\ref{thm:rays} on the unit torus with these generators.

\step{Monotonicity}
For a nonnegative sequence $s$ and $\alpha>1$, write
$p_j=s_j-\alpha s_{j-1}$. Then
\[ p_{j+1}-\alpha^{-1}p_j=s_{j+1}-(\alpha+\alpha^{-1})s_j+s_{j-1} . \]
If the right side is nonnegative at every interior index and
$s_0=0$, induction from $p_1=s_1\ge0$ gives $s_j\ge\alpha s_{j-1}$.
If the last term is zero, we can apply the comparison backwards.

Take $(v,\alpha,G)=(u,\lambda,G_+)$ or, for $b\ge3$,
$(-u,\rho,G_-)$. We claim that almost everywhere
\[ \alpha^{-j}(v_j-\log2)_+\ \uparrow\ G . \]
Set $s_j=(v_j-\log2)_+$ and $k=\alpha+\alpha^{-1}\ge3$.
When $s_j>0$, the recurrence gives
$v_{j+1}+v_{j-1}\ge k v_j-\log2$, since $|1+t_j^{-d}|\ge1/2$
for $v=u$ and $|1+t_j^d|\le2$ for $v=-u$.
Thus $s_{j+1}+s_{j-1}\ge k s_j+(k-3)\log2\ge k s_j$.
The inequality $s_{j+1}+s_{j-1}\ge k s_j$ also holds when
$s_j=0$, so the comparison applies from $s_0=0$.
The limit follows from \eqref{eq:expansion} for $f=x$ with
$1<\eta<\alpha$, since $G_+G_-=0$ when both rays occur.
Near $(1,1)$ we have $u_3>\log2$, and near $y^d=-1$ we have
$-u_2>\log2$. Thus $c_\pm=\int G_\pm\,d\mu$ are positive
whenever defined.

\step{The transition at $b=2$}
Monotonicity gives $u_n\le\lambda^nG_++\log2$.
On the set $u_2=\log|1+y^d|<-2$, of measure
$\delta=2\arcsin(e^{-2}/2)/\pi$, the differences
$\Delta u_j=u_j-u_{j-1}$ satisfy
$\Delta u_{j+1}=\Delta u_j+\log|1+t_j^d|\le\Delta u_j+e^{du_j}$.
Since $\Delta u_2<-2$ and $\sum_{j\ge2}e^{1-j}<1$,
induction gives $\Delta u_j<-1$ and $u_j\le1-j$ for $j\ge2$.
Integrating gives $m(t_n)\le c_+\lambda^n-\delta n+O(1)$,
and Theorem~\ref{thm:rays} gives the asserted limit.

\step{An annulus of expansion}
For $b\ge3$ we show that the probability of staying in a
suitable annulus decays exponentially.
Set $\xi=b/a$, $r=(1-\xi)^{1/4}\xi^{b/(2d)}$ and $R=5/3$.
For $B(t)=tP'(t)/P(t)$ we have
\begin{equation}\label{eq:annulus}
 r^{b-2}(1+r^d)<1<R^{b-2}(R^d-1),\qquad
 |B(t)|\ge b\quad\text{if }|P(t)|\ge r^2 .
\end{equation}
Indeed, $\log r\le-3\xi/4$ by $\log s\le s-1$, and
$r^d\le\xi^{3/2}(1-\xi)^{1/4}<3\xi/4$ since
$\xi^2(1-\xi)\le1/4$. The outer inequality follows from
$R(R-1)>1$. To see the choice of $r$, suppose $|B(t)|<b$.
Then $|b+at^d|<b|1+t^d|$, so with $s=|t|^{2d}$ we have
$|1+t^d|^2<1-s/\xi$. Hence
\[ |P(t)|^2<s^{b/d}(1-s/\xi)\le(1-\xi)\xi^{2b/d}=r^4 , \]
where the maximum occurs at $s=\xi^2$.

Let $A=\{r<|t|<R\}$. Take $t_1\in A$ and arbitrary $t_2$.
Starting with $C_2=t_2/t_1$, the recurrence makes $C_j,t_j$
polynomials in $t_2$ whose leading coefficients are powers of
$t_1$ for $j\ge2$. Zeros persist. At the first exit we have
$|C_j|<1$ if $|t_j|\le r$ and $|C_j|>1$ if $|t_j|\ge R$.
By \eqref{eq:annulus} the ratios then decay or grow at least
geometrically, so $|t_j|$ tends to zero or infinity. In particular,
$t_n\in A$ implies $t_1,\ldots,t_n\in A$.

\step{Inverse branches and volume}
Write $t_j=e^{iz_j}$ and let $S$ be the strip
$-\log R<\operatorname{Im}z<-\log r$. For $n\ge2$ we solve
for $z_2$ in terms of $\zeta=z_1$ and $w=z_n$ in $S$.
For $2\le j<n$ we have $r^2<|P(t_j)|=|t_{j-1}t_{j+1}|<R^2$.
By \eqref{eq:annulus} we can therefore shrink $S$ equally at
both edges to a fixed open strip $S_0$ containing the real
axis and all these $z_j$.

Differentiating the recurrence with respect to the initial
angles gives
\[ \dot z_{j-1}+\dot z_{j+1}=B(t_j)\dot z_j\qquad(2\le j<n) . \]
Since $|B(t_j)|\ge b=\rho+\rho^{-1}$, the backward comparison
for $|\dot z_j|$ gives $|\dot z_2|\le\rho^{-1}|\dot z_1|$
whenever $\dot z_n=0$. A multiple root in $t_2$ would give
$\dot z_n=0$ for $\dot z_1=0$, $\dot z_2=1$, a contradiction.
The leading coefficient never vanishes, so the simple nonzero
roots form a finite covering of $S^2$. Since $S^2$ is simply
connected, we can take logarithms to obtain holomorphic branches
$z_2=\phi(\zeta,w)$, one per root modulo $2\pi$, with
$|\partial_\zeta\phi|\le\rho^{-1}$.

Write $\Sigma,\Sigma_0$ for one period $0\le\operatorname{Re}z<2\pi$
of $S,S_0$ respectively. By change of variables the volume
of pairs $(z_1,z_2)\in\Sigma^2$ with $t_n\in A$ is
\[ V_n=\int_{\Sigma^2}H_n(\zeta,w)\,dA(\zeta)\,dA(w),\qquad H_n=\sum_\phi|\partial_w\phi|^2 , \]
where $dA$ denotes planar area. The sum is subharmonic and
periodic in each variable, since translation by $2\pi$ permutes
the branches modulo $2\pi$.

If $t_{n+1}\in A$, then $z_n\in S_0$, so $V_{n+1}$ is at most
the same integral over $\Sigma\times\Sigma_0$.
For fixed $\zeta$ the horizontal mean of $H_n$ is convex in
$\operatorname{Im}w$, since its second derivative is the mean
of $\Delta_w H_n\ge0$ by periodicity. The average of a convex
function over an interval is nondecreasing in its length at
fixed center. Thus $V_{n+1}\le\theta V_n$, where $\theta<1$
is the ratio of the widths of $S_0$ and $S$.

\step{Restriction to the unit torus}
For $x,y\in\T$ the angles $\zeta=\arg y$ and $\gamma=\arg t_2$
are independent and uniform since $t_2=P(y)/x$. Thus
\[ z_1=\zeta,\qquad z_2=\gamma+ig(\zeta),\qquad g(\zeta)=-\log|1+e^{id\zeta}| . \]
Write $h=|t_2|=2|\cos(d\zeta/2)|$. If $n\ge3$ and $t_n\in A$,
then $r<h<3/2$, since $h\ge3/2$ gives
$|t_3|\ge h^b(h^d-1)\ge27/16>R$.
On each of the $2d$ arcs where $r<h<3/2$,
\begin{equation}\label{eq:transverse}
 |g'(\zeta)|=\frac{d\sqrt{4-h^2}}{2h}>\frac{\sqrt7}{6}>\frac25>\rho^{-1}\ge|\partial_\zeta\phi| .
\end{equation}
For fixed $w\in\Sigma$, the difference
$g(\zeta)-\operatorname{Im}\phi(\zeta,w)$ is strictly monotone
on each arc. Thus each branch meets the torus at most once
per arc, since a zero determines $\gamma$ modulo $2\pi$.

At a crossing $\partial_w\phi\ne0$ by simplicity. Implicit
differentiation of $\gamma+ig(\zeta)=\phi(\zeta,w)$ modulo
$2\pi$ and \eqref{eq:transverse} give
\[ \left|\det\frac{\partial(\zeta,\gamma)}{\partial(\operatorname{Re}w,\operatorname{Im}w)}\right|=\frac{|\partial_w\phi|^2}{|g'(\zeta)-\operatorname{Im}\partial_\zeta\phi|}\ll|\partial_w\phi|^2 . \]
Summing over the crossings bounds the density of $w$ on
$\Sigma_0$ under Haar measure by a constant times
\[ \sum_\phi\sup_{[0,2\pi]\times\Sigma_0}|\partial_w\phi|^2\ll V_n . \]
The last bound follows by applying the submean inequality on
bidisks of fixed radius, summing over $\phi$ and integrating
$H_n$ over finitely many translates of $\Sigma^2$.
Thus $\mu\{t_{n+1}\in A\}\le\mu\{z_n\in S_0\}\ll\theta^n$.
Almost every orbit therefore escapes.

\step{Exponential decay of the error}
For $\ell\in\{1,d\}$ write $E_\ell(t)=\log|1+t^\ell|-\ell\log^+|t|$.
Then $\|E_\ell(t_j)\|_*$ stays bounded and $\|E_\ell(t_j)\|_{L^1}$
decays exponentially. For $j\ge3$ the density bound gives both
estimates on $S_0$, since the singularities are logarithmic. Outside $S_0$ we have
$|E_\ell(t_j)|\ll e^{-|u_j|}$. For large $j$ either
$t_{\lfloor j/2\rfloor}\in A$, an event of exponentially small
measure, or $|u_j|\gg j$ by the ratio bounds after exit.
For $j=1,2$ apply Lemma~\ref{lem:substitution} to the identity.

Now take $s_j=(v_j)_+$ and $p_j=s_j-\alpha s_{j-1}$.
The recurrence reads $u_{j+1}+u_{j-1}=\max(au_j,bu_j)+E_d(t_j)$.
Taking the positive part after choosing the sign of $v$ gives
\[ |p_{j+1}-\alpha^{-1}p_j|\le |E_d(t_j)|+|u_{j-1}|\one_{\{t_{j-1}\in A\}} . \]
Indeed, $(\pm\max(au_j,bu_j))_+=(\alpha+\alpha^{-1})s_j$,
and the positive part is $1$-Lipschitz. The difference
$s_{j+1}+s_{j-1}-(v_{j+1}+v_{j-1})_+$ lies in $[0,|v_{j-1}|]$
and vanishes if $t_{j-1}\notin A$, since the signs then agree.
Thus $\|p_j\|_*$ stays bounded and $\|p_j\|_{L^1}$ decays
exponentially, since $\alpha^{-1}<1$.
As $\alpha^{-j}s_j\to G$, telescoping gives
\[ \alpha^nG-s_n=\sum_{k\ge1}\alpha^{-k}p_{n+k} . \]
The same bounds hold for this remainder. Integrating for
both signs gives the first formula, and
$\log|1+1/t_n|=u_n^-+E_1(t_n)$ gives the second.
\end{proof}

These maps lie outside Theorem~\ref{thm:one}. Along any
irreducible factor of $1+y^d$ the orders $e_j$ of $t_j$ satisfy
$e_1=0$, $e_2=1$ and $e_{j+1}=be_j-e_{j-1}$ whenever $e_j>0$.
Thus $e_n\ge n-1$ for $n\ge1$. In an invariant Krull domain
these orders would all be orders of $x$ at height-one primes,
a finite set of values by Section~1.

\subsection{Slow convergence without a dynamical degree gap}\label{sec:slow}

The finiteness assumption in the geometric estimate of
Theorem~\ref{thm:group} is essential. We construct a birational
map with $D_n\asymp\lambda^n$ and integral Laurent iterates
for $n\ge0$. For one coordinate $x$ we will have
\[ \lambda^{-n}m(x_n)\longrightarrow 22\log 2,\qquad 22\log 2-\lambda^{-n}m(x_n)\gg n^{-2}\quad\text{for infinitely many }n . \]

\step{An irrational rotation}
Let $\lambda=(3+\sqrt5)/2$ and
\[ P(t)=(t^2-t)^2+7(t^2-t)+1=(t^2-t+\lambda^2)(t^2-t+\lambda^{-2}) . \]
Its roots are $\lambda e^{\pm i\theta}$ and two numbers in $(0,1)$.
If $\theta/\pi$ were rational, every conjugate of
$2\cos\theta=\lambda^{-1}$ would lie in $[-2,2]$, whereas
$\lambda>2$. Let $A$ be the companion matrix of $(t^2-3t+1)P(t)$
with ones on the superdiagonal. It has determinant one, and
$\|A^n\|\asymp\lambda^n$ since the six roots are distinct.
For $j\ge0$ define
\[ s_j=20(\lambda^j+\lambda^{-j}-2)+\sum_{P(\alpha)=0}\alpha^j-4,\qquad w=(s_{j+1}-s_j)_{0\le j<6} . \]
Newton's identities give $s_j\in\Z$. We have $s_0=0$ and
\[ 18\lambda^j-44\le s_j\le(20+2\cos(j\theta))\lambda^j-22 . \]
In particular $s_{j+1}-s_j\ge(18\lambda-22)\lambda^j-22>0$.

For $z=(z_0,\ldots,z_5)$ take $M(z)=2^wz^A$, with the rows
of $A$ as exponents. The differences of the $s_j$ satisfy the
companion recurrence. Thus $(A^jw)_i=s_{i+j+1}-s_{i+j}$,
and summing over $0\le j<n$ gives
$(M^n(z))_i=2^{s_{n+i}-s_i}(z^{A^n})_i$.
In particular, for $Z_n=(M^n(z))_0$ we have
\[ \log|Z_n|=s_n\log 2\quad(z\in\T^6),\qquad \lambda^{-n}m(Z_n)=(20+2\cos(n\theta))\log 2+o(1) . \]
Since $s_{j+1}-s_j\to\infty$, the last coordinate of $M^n$
eventually has the largest measure. After division by $\lambda^n$
neither measure converges on any arithmetic progression, since
the phases are dense on each progression.

\step{A convergent normalized measure}
We couple the oscillating coordinate to a recurrence with
the same growth rate. Take $F(x,y,z)=(x^2(x+z_0)/y,x,M(z))$.
This map is birational with logarithmic Jacobian one.
With $x_{-1}=y$ and $x_0=x$, the identity
$x_{j+1}/x_j=(x_j/x_{j-1})(x_j+Z_j)$ gives integral Laurent
iterates by induction.

Write $\Delta W_j=W_j-W_{j-1}$. For the weights $W_j,V_j$
of $x_j,Z_j$ in a unit direction we have
\[ \Delta W_{j+1}=\Delta W_j+\max(W_j,V_j),\qquad |V_j|\ll\lambda^j . \]
For $Y_j=C\lambda^j$ we have $\Delta Y_{j+1}=\Delta Y_j+Y_j$.
Choose $C$ so that $Y_j\ge|V_j|$ for all $j\ge0$,
$Y_0\ge|W_0|$ and $\Delta Y_0\ge|\Delta W_0|$.
Then $|W_j|\le Y_j$ and $|\Delta W_j|\le\Delta Y_j$ by induction. Together
with $\|A^n\|\asymp\lambda^n$ this gives $D_n\asymp\lambda^n$.
The oscillation of $\lambda^{-n}m(Z_n)$ rules out a strict
gap by Theorem~\ref{thm:rays} and a finite group by
Theorem~\ref{thm:group}. By log-concavity, $\lambda_2=\lambda^2$.

On the unit torus let $X_j=\log|x_j|$ and $L_j=\log|Z_j|=s_j\log 2$,
omitting the null set of orbits hitting zero. For fixed $n\ge1$ set
\[ \delta_n=\min_{1\le j\le n}(2-2\cos(j\theta)),\qquad C_n=(22-\delta_n)\log 2 . \]
For $Y_j=C_n\lambda^j-\log2$ the upper bound on $s_j$
gives $L_j\le Y_j$ for $1\le j<n$, and $L_0=0<Y_0$. Thus
\[ \Delta X_{j+1}-\Delta X_j\le\log(e^{X_j}+e^{L_j}),\qquad \Delta Y_{j+1}-\Delta Y_j=C_n\lambda^j\ge\log(e^{Y_j}+e^{L_j}) . \]
Since $X_0=\Delta X_0=0$, induction on values and first
differences gives $X_n\le Y_n$. Thus for $m_j=m(x_j)$ we have
$0\le m_n\le C_n\lambda^n$, the lower bound following from
integrality.

The same recurrence gives a lower bound after integration.
By \eqref{eq:defect} for $f=x+z_0$,
\[ \Delta m_{j+1}-\Delta m_j=\int\max(X_j,L_j)\,d\mu+O(j+1)\ge\max(m_j,L_j)-O(j+1) . \]
Write $a_j=\lambda^{-j}m_j$ and $S_j=a_j-\lambda^{-2}a_{j-1}$.
Since $\lambda+\lambda^{-1}=3$,
\[ \lambda^{j+1}(S_{j+1}-S_j)=m_{j+1}-3m_j+m_{j-1}\ge(L_j-m_j)_+-O(j+1) . \]
The sequence $S_j$ is bounded and its negative increments
are summable. Hence $S_j$ converges. Dividing the inequality
by $\lambda^{j+1}$ gives $\lambda^{-j}(L_j-m_j)_+\to0$.
Since $a_j=S_j+\lambda^{-2}a_{j-1}$, the normalized measures
also converge. Their limit is at least
$\limsup_j\lambda^{-j}L_j=22\log2$, proving equality.

Finally, for $j\ge1$ let $p_j$ be the nearest integer to $j\theta/(2\pi)$
and $e_j=|j\theta/(2\pi)-p_j|$. At successive record minima
$r<k$ the fractions $p_r/r,p_k/k$ differ, since equality
would give $e_k=(k/r)e_r$. Hence
$1\le|kp_r-rp_k|\le k e_r+r e_k<2k e_r$. It follows that
\[ \delta_{k-1}=4\sin^2(\pi e_r)\ge16e_r^2>4/k^2 . \]
The upper bound $a_{k-1}\le C_{k-1}$ gives the claimed
deficit. A geometric error bound in Theorem~\ref{thm:group}
would force geometric convergence here, since every tail of
the powers of $g$ is dense and the limiting function on the
group would therefore be constant.

\subsection{Averaged error on the original unit torus}\label{sec:product}

We use recurrences of rank two to produce a linear error in
dimension four and to test the sufficient conditions of
Proposition~\ref{prop:boundary} on surfaces.

\step{The invariant ring}
Starting with $(t_0,t_1)=(x,y)$, take
\[ t_{j-1}t_{j+1}=P_j(t_j),\qquad P_{j+2}(t)=P_j^*(t)=t^dP_j(1/t) , \]
where the $P_j\in\Z[t]$ are monic of degree $d\ge2$ with
constant term one. For any positive period $h$ of $(P_j)$,
the map $(x,y)\mapsto(t_h,t_{h+1})$ is birational with
logarithmic Jacobian one. We verify the \emph{strong Laurent
phenomenon} directly over a normal Noetherian domain $D$
containing $\Z$. This lets us use one such ring as the
coefficient ring for a second recurrence. For the corresponding
rank two results see \cite[Theorems~A.2 and~A.3]{BLM} and, in
the palindromic case, \cite[Theorem~2.5]{Rupel}.

Take $x,y$ algebraically independent over $D$ and set
$B_j=D[t_{j-1},t_j,t_{j+1},t_{j+2}]$. Modulo $t_{j+1}$
in $B_j$ we have $t_jt_{j+2}=1$, so
\[ P_{j+2}(t_{j+2})\equiv t_{j+2}^d P_j(t_j)\equiv0\pmod{t_{j+1}} . \]
Hence $t_{j+3}\in B_j$. Reversing the recurrence gives
$B_j=B_{j+1}$, so $A=B_0$ contains every $t_j$ and is invariant
under the shift by $h$. Write
$\mathcal L_j=D[t_j^{\pm1},t_{j+1}^{\pm1}]$. Then
\[ A[x^{-1}]=D[x^{\pm1},y,P_0(x)/y]=\mathcal L_{-1}\cap\mathcal L_0 . \]
Indeed, a Laurent polynomial in $y$ over $D[x^{\pm1}]$ belongs
to $\mathcal L_{-1}$ precisely when its coefficient of $y^{-m}$
is divisible by $P_0(x)^m$ for every $m>0$. Similarly
$A[y^{-1}]=\mathcal L_0\cap\mathcal L_1$. Since
$x t_2=P_1(y)\equiv1\pmod y$, the elements $x,y$ generate the
unit ideal. Hence $A=\bigcap_{j=-1}^1\mathcal L_j$ is normal,
and it is Noetherian by finite generation. Moreover
$A^\times=D^\times$. Indeed, a unit $u x^a y^b$ of $\mathcal L_0$
with $u\in D^\times$ is invertible in $\mathcal L_{-1}$ only
if $b=0$ and in $\mathcal L_1$ only if $a=0$.

For $D=\Z$ this gives an invariant Krull domain with only
the units $\pm1$. Each exchange acts on weights by
$(X,Y)\mapsto(Y,dY_+-X)$.
For $d>2$ let $\alpha>1$ satisfy $\alpha+\alpha^{-1}=d$.
The ray through $(1,\alpha)$ has rate $\alpha^h$ for the
shift by $h$. Thus $\lambda\ge\alpha^h>1$. Since $\lambda_2=1$,
Theorem~\ref{thm:one} gives a single expanding ray and
$\lambda=\alpha^h$.

\step{A linear term in dimension four}
First take $P_j(t)=t^4+ct^2+1$ for an integer $c\ge6$ and
$h=1$, so $\lambda=2+\sqrt3$. On $\T^2$ we have
$|t_2|=|c+y^2+y^{-2}|\ge c-2$. For $|t|\ge c-2$ we have
$c|t|^{-2}+|t|^{-4}<1/2$, so $|P_j(t)|\ge |t|^4/2$.
Induction gives $|t_{j+1}|\ge |t_j|^3/2$ for $j\ge2$.
Thus $\log|t_n|=\log^+|t_n|$ for $n\ge2$. Integrating
\eqref{eq:positive} gives $m(t_n)=C\lambda^n+O(1)$ with
$C>0$ by Theorem~\ref{thm:one}.

Take the product with $(u,v)\mapsto(v,(1+v^2)/u)$, writing
$s_n$ for the iterate of $u$. Apply the ring argument to this
second recurrence with $D=\Z[t_j:j\in\Z]$. The resulting
Krull domain $D[s_j:j\in\Z]$ has only the units $\pm1$ and
is invariant under the simultaneous shift. The logarithmic
Jacobian of the product is one.

The identity $s_{n+1}+s_{n-1}=((1+u^2+v^2)/(uv))s_n$
gives at most linear degree growth for the second factor.
Thus the relative dynamical degrees over the first factor
are all one. By the product formula \cite[Theorem~1.1]{DN}
the first two dynamical degrees are both $\lambda$, so the
gap is strict. Hone \cite[Theorem~2.2]{Hone} proved that
$m(s_n)=C'n+O(1)$ with $C'>0$ (see also \cite[Example~9.4]{Gap}).
Thus for $f=xu$ we obtain
\[ m(t_n s_n)=C\lambda^n+C'n+O(1) . \]

\step{Slow escape on a surface}
The next maps agree with the identity to high order at a fixed point.

\begin{proposition}\label{prop:sublevel}
For each integer $k\ge4$ there is a birational surface map
satisfying the hypotheses of Theorem~\ref{thm:one} with
$A^\times=\{\pm1\}$ for which
\[ \mu\{G<s\}\gg_k(\log(1/s))^{-2/(k-1)}\qquad(s\downarrow0) . \]
For these maps $L$ is not integrable on $\T^2$.
\end{proposition}

\begin{proof}
The map $R(x,y)=(y,-1/x)$ has order four. For $z_*=(1,1)$
the second coordinates of $R^j(z_*)$, $0\le j<4$, are
$1,-1,-1,1$. We approximate $R$ at these pairs by four
exchanges of large degree.

Set $d=2^{2k-2}$. We seek a monic $P\in\Z[t]$ of degree $d$
with $P(0)=1$ such that
\[ P(t)\equiv-1\pmod{(t-1)^k},\qquad P(t)\equiv-t^d\pmod{(t+1)^k} . \]
The second congruence makes the reciprocal polynomial
$P^*(t)=t^dP(1/t)$ congruent to $-1$ modulo $(t+1)^k$.
To see that the congruences are compatible over $\Z$, let
$I=(t-1,t+1)=(t-1,2)$. Then
\[ 1-t^d=(1-t)\prod_{j=0}^{2k-3}(1+t^{2^j})\in I^{2k-1}\subseteq\big((t-1)^k,(t+1)^k\big) . \]
Indeed each factor lies in $I$, and in a product of $2k-1$
generators one occurs at least $k$ times. Write $1-t^d=H(t)(t-1)^k+K(t)(t+1)^k$
over $\Z$. Let $E$ be the remainder of $-1+H(t)(t-1)^k$
modulo $(t^2-1)^k$. Since $\deg E<2k<d$, we can take
\[ P(t)=E(t)+(t^2-1)^k\big(t^{d-2k}+(-1)^k(1-E(0))\big) . \]

Take $(P_1,P_2,P_3,P_4)=(P,P^*,P^*,P)$ and extend
periodically. Then $P_{j+2}=P_j^*$, so the preceding argument
applies with $h=4$ to $F(x,y)=(t_4,t_5)$.

By construction the $j$th exchange agrees with $R$ through
degree $k-1$ at $R^{j-1}(z_*)$ for $1\le j\le4$. Thus $F$
fixes $z_*$ and agrees with $R^4=\mathrm{id}$ through degree
$k-1$. In complex angular coordinates $z=z_*e^{i\zeta}$, it
moves $\zeta$ by at most $C\|\zeta\|_\infty^k$ near zero.

For small $q>0$ the bidisk of radius $q$ stays in the bidisk
of radius $2q$ through $N=\lfloor c q^{1-k}\rfloor$ iterates
for a sufficiently small fixed $c>0$. Indeed, up to the first
exit the total displacement is at most $NC(2q)^k<q$.
Applying \eqref{eq:positive} to the second coordinate at time $N$ gives
\[ U_{z_*}(q)\ll\lambda^{-N}\le C_0\exp(-c_0 q^{1-k}) . \]
Taking $q$ to be a sufficiently small constant times
$(\log(1/s))^{-1/(k-1)}$ gives $G<s$ on a real square of
Haar measure comparable to $q^2$.

We have $G(z_*)=0$ and claim that $z_*\in J$. If $G$
vanished on a neighborhood of $z_*$, then \eqref{eq:positive}
would bound both coordinates of every iterate uniformly on
a smaller neighborhood. Yet $F\ne\mathrm{id}$ since $\lambda>1$.
In the Taylor expansion of $F^n-\mathrm{id}$ at $z_*$ the
first nonzero homogeneous term is $n$ times that of
$F-\mathrm{id}$, contrary to Cauchy's estimates. Thus $U_{z_*}(q)>0$ for every $q>0$.
For $z=z_*e^{i\zeta}\in\T^2$ with $q=\|\zeta\|_\infty$ small
and positive, we have
\[ 0<U_z(2q)\le U_{z_*}(3q),\qquad U_z(s_0)\ge U_{z_*}(s_0/2)>0 . \]
Comparing these radii gives $L(z)\gg q^{1-k}/\log(1/q)$,
which is not locally integrable in two real dimensions for $k\ge4$.
\end{proof}

Since $B_n=3$ at $z_*$, Proposition~\ref{prop:derivatives}(2)
gives $\Psi(z_*)=\infty$. Nearby, $\Psi$ may be much smaller
than $L$ because it also depends on the distance to $J$.

The squares in the proof contribute $o(1)$ to the $L^1$ error.
Indeed, take $q=c'n^{-1/(k-1)}$ with $c'>0$ so small that
the bidisk of radius $4q$ stays within radius $8q$ through
time $n$. If a nonzero polynomial $p$ has order $\nu$ at $z_*$,
then $|p_n|\ll_p q^\nu$ on the first bidisk. Since $D(F^n)(z_*)=I$,
the first nonzero Taylor term of $p_n$ is independent of $n$.
By Cauchy's estimate, both $V(q)$ and $V(4q)$ in \eqref{eq:square}
equal $\nu\log q+O_p(1)$. Thus the mean of $\log^-|p_n|$
on $I_{z_*}(q)$ is $\nu\log(1/q)+O_p(1)$. By \eqref{eq:positive}
the contribution to the error is $O_p(q^2\log(1/q))$.
Applying this to the numerator and denominator gives the
claim for rational functions.

\step{An open question}
In the single-ray surface case of Theorem~\ref{thm:one}, does
every $f\in\C(x,y)^\times$ satisfy
\[ \sup_{n\ge0}\big\|\log|f_n|-\lambda^n h_f(r)G\big\|_{L^1(\T^2)}<\infty\;? \]
By Proposition~\ref{prop:boundary} it would suffice to prove
that $\Psi$ is integrable on the original unit torus.

\vspace{.5cm}
\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChapGPT 6.0 Pro and ChatGPT 6.2 Astra to explore proof arguments, draft manuscript, and revise the exposition. 
That author takes full responsibility for the mathematical content.


\end{document}